\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={A Positive Fraction of Every Drum's Modes Obeys Pólya's (1954) Conjecture, and So Do All Riesz Means from Order 19/20},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Dirichlet Riesz means below order one]{A Positive Fraction of Every Drum's Modes Obeys P\'olya's (1954) Conjecture, and So Do All Riesz Means from Order 19/20}
\author{Dave Goel}
\subjclass[2020]{Primary 35P15; Secondary 35P20, 35J05, 47A75}
\keywords{Riesz means, Dirichlet eigenvalues, P\'olya's conjecture, Berezin--Li--Yau inequality, Weyl law, heat content, eigenvalue counting function, heat trace, sets of finite perimeter, capacity}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25660978}{December 26, 2026, 16:10 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/XFBNG.VBRMG}{mathpreprints.org/XFBNG.VBRMG}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
P\'olya conjectured in 1954 that the number of Dirichlet eigenvalues up to any energy is at most the leading term of Weyl's law.
Riesz means sum positive powers of the differences between that energy and the eigenvalues below it.
We prove the sharp upper bound with strict inequality for every real order from 19/20 onward, at every positive energy, on every open set of finite positive volume in every dimension.
In dimensions at least two we also bound these means by the corresponding sums for the individual Weyl predictions.
In each interval from a sufficiently large rank to sixteen times that rank, a positive fraction of these eigenvalues exceed their predictions in long consecutive blocks.
Our proof compares the spectral deficit with the amount of heat lost through the boundary.
For such sets of finite perimeter in dimensions at least two, we determine when the perimeter gives the exact second term of the heat trace and of the Riesz means.
Equality in the limiting boundary correction at a single positive order implies equality at every positive order and for both heat trace and heat content.
The criterion measures the capacity of the part of the complement where a Gaussian average of the indicator of the set exceeds one half by any fixed margin between zero and one half.
The conjecture for every individual eigenvalue remains open.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/XFBNG.VBRMG}{mathpreprints.org/XFBNG.VBRMG} and \href{https://github.com/david44hello/paper_riesz_means_below_order_one/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-26, 16:10 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25660978}{doi:10.5281/zenodo.25660978} (latest \href{https://doi.org/10.5281/zenodo.25660977}{25660977}) \textperiodcentered{} \href{https://github.com/david44hello/paper_riesz_means_below_order_one/tree/v1}{GitHub v1}
\item \textbf{2026-12-26, 16:45 UTC} --- Part~A, first posted as \emph{Perimeter Gives the Exact Boundary Term of Heat Trace and Riesz Means Precisely When Interior Cracks Have Negligible Capacity}: \href{https://doi.org/10.5281/zenodo.25661665}{doi:10.5281/zenodo.25661665} \textperiodcentered{} \href{https://github.com/david44hello/paper_perimeter_boundary_term_capacity/tree/v1}{GitHub}
\item \textbf{2026-12-26, 20:58 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25666736}{doi:10.5281/zenodo.25666736} \textperiodcentered{} \href{https://github.com/david44hello/paper_riesz_means_below_order_one/tree/v2}{GitHub v2}
\item \textbf{2026-12-28, 00:25 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25701028}{doi:10.5281/zenodo.25701028} \textperiodcentered{} \href{https://github.com/david44hello/paper_riesz_means_below_order_one/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}\mathchardef\UrlBigBreakPenalty=10000 Lean source link (when available):\\\url{https://github.com/david44hello/paper_riesz_means_below_order_one/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and results}

\paragraph{Main results.}
We compare the Dirichlet eigenvalue count and its Riesz means with the predictions of Weyl's law.
Heat loss controls the error and helps identify the boundary correction.

\noindent\textit{I. Bounds at each energy.}
On every open set of finite positive volume, the Dirichlet Riesz mean lies strictly below the sharp semiclassical bound for every order at least $19/20$ and every positive energy (Theorem~\ref{main}).
For $d\ge2$ we compare it with the discrete Weyl sequence as well (Theorem~\ref{ds:main}).
In these dimensions, at order zero we obtain long blocks of individual ranks with a quantitative improvement over the Weyl prediction (Theorem~\ref{br:main}).

\noindent\textit{II. The boundary correction.}
For a fixed set as above with finite distributional perimeter in $d\ge2$, the perimeter gives a sharp lower bound on the boundary correction for the heat trace and every positive Riesz order.
Theorem~\ref{K:surf:fixed} characterizes equality by a capacity condition.
Theorem~\ref{K:surf:moving} gives the corresponding bounds and equality criteria for sequences of domains whose averaged translation quotients at every fixed scale are asymptotic to the quotient at scale one.
Corollary~\ref{K:surf:fixedranks} gives individual rank improvements in every fixed relative window of sufficiently large ranks, even when the capacity condition fails.

The link is Corollary~\ref{lc:all}. It controls the absolute error of the count in volume units by the expected heat loss at a random time.
Section~\ref{K:surf:transfer} uses that control to pass from heat trace asymptotics to every positive order.

Part~A, whose numbers carry the letter A, contains the results of \emph{Perimeter Gives the Exact Boundary Term of Heat Trace and Riesz Means Precisely When Interior Cracks Have Negligible Capacity} (first posted December 26, 2026), which this paper replaces.

\paragraph{The counting problem.}
In 1954 P\'olya \cite{Polya} conjectured that the number of Dirichlet eigenvalues of a bounded open set
up to any energy is at most the leading term of Weyl's law. Riesz means of order $\sigma$ replace the count by
the sum of the powers $(E-\lambda_j)_+^\sigma$ over the eigenvalues, where $x_+=\max(x,0)$.
At order zero we count all eigenvalues up to and including $E$, so the conjecture is the case $\sigma=0$.
The sharp bound at one order implies it at every larger order, by integration in the energy. It is
classical for $\sigma\ge1$ \cite{Berezin}. We prove it for $\sigma\ge19/20$ on every open set of finite
positive volume in every dimension, and we find many individual eigenvalues that satisfy P\'olya's bound.
The conjecture itself remains open, and we do not claim that $19/20$ is optimal.

For an open $U\subset\mathbb R^d$ of finite positive volume,
$d\ge1$, let $\lambda_j$ be the eigenvalues of the Dirichlet
Laplacian $A=-\Delta_U^D$, with multiplicity, and
$N_U(E)=\#\{j:\lambda_j\le E\}$ (the closed count). For $E>0$ write
$d_U(E)=L_{0,d}|U|E^{d/2}-N_U(E)$ with the constant below.
The form domain $H^1_0(U)$
embeds compactly in $L^2(U)$ by local compactness and the
uniform $L^2$ tail bound from Sobolev embedding into some
$L^p$, $p>2$. For $k>0$ and $\sigma>0$ write
\[
 L_{\sigma,d}=\frac{\Gamma(1+\sigma)}
 {(4\pi)^{d/2}\Gamma(1+\sigma+d/2)},\qquad
 E_\sigma(U,k)=|U|-\frac{\sum_j(k^2-\lambda_j)_+^\sigma}
                              {L_{\sigma,d}k^{d+2\sigma}} .
\]
The same formula for $L_{\sigma,d}$ at $\sigma=0$ gives the
volume of the unit ball divided by $(2\pi)^d$. We also write
$E_0(U,k)=|U|-N_U(k^2)/(L_{0,d}k^d)=d_U(k^2)/(L_{0,d}k^d)$. Thus $E_\sigma$ is the
deficit in the sharp bound, in units of volume, and we call it the normalized deficit.

For $s>0$ let
\[
 D_U(s)=\min_{v\in H^1_0(U)}\int_U\big(|1-v|^2+s|\nabla v|^2\big).
\]
This is the expected loss of Dirichlet heat content at an exponential time of mean $s$, see \eqref{ht:loss}.
For real $t\ge0$ put $P_t=(t/(L_{0,d}|U|))^{2/d}$. We call $P_j$ the Weyl prediction for $\lambda_j$. P\'olya's conjecture
says that $\lambda_j\ge P_j$ for all $j$. The comparison of $\sum_j(k^2-\lambda_j)_+^\sigma$ with
$\sum_{j\ge1}(k^2-P_j)_+^\sigma$ is called the discrete comparison.

\begin{theorem}\label{main}
For every $d\ge1$, every open set $U\subset\mathbb R^d$
of finite positive volume, every $k>0$ and $\sigma\ge19/20$,
\[
             \sum_j(k^2-\lambda_j)_+^\sigma
                       < L_{\sigma,d}|U|k^{d+2\sigma}.
\]
\end{theorem}

The constant on the right is sharp by the leading Weyl law
even on a cube. The classical Berezin inequality \cite{Berezin} gives the
upper bound from order one onward. Frank and Larson
\cite[Theorem~1.1]{FL} proved that for bounded convex sets
in each fixed dimension the sharp bound holds for some orders below one. They also obtained
a threshold depending on the set for Lipschitz sets of finite
measure \cite[Corollary~4.4]{FL}. We obtain an
interval common to all dimensions without convexity, boundary
regularity, connectedness or boundedness. We prove two quantitative
bounds.
\begin{itemize}
\item For $\sigma\ge1$, Theorem~\ref{ht:comparison} bounds
$E_\sigma$ above and below by absolute multiples of the expected
heat content loss at an exponential time of mean
$(d+2\sigma)/(12k^2)$. The constants are one and seven.
The method starts with the Fourier identity and scalar
multiplier estimate of \cite{Sums}, where the comparison
involves a whole-space resolvent. Keeping a single function
in the Dirichlet form domain through two averages gives a
Dirichlet resolvent, including the effect of null sets removed
from the interior. Corollary~\ref{ht:trace} compares the heat
trace deficit with heat content loss.
\item For $19/20\le\sigma\le1$, Theorem~\ref{ht:below}
bounds $E_\sigma$ below by $E_1/100$.
The new ingredient is an estimate on the excess of the count
above the Weyl volume term. We prove it by estimating a
commutator on both sides of the transverse unit sphere, using
part of the longitudinal kinetic energy on the outer side.
\end{itemize}
Together these estimates prove Theorem~\ref{main}. We also
extend the discrete comparison of \cite[Corollary~1.7]{Sums} to
the same range $\sigma\ge19/20$ in every dimension $d\ge2$
(Theorem~\ref{ds:main}).

For $d\ge2$ at order zero, \cite[Corollary~1.6]{Sums} gives infinitely
many individual ranks satisfying P\'olya's bound with a gain
of surface order. We prove that such ranks occur in long
consecutive blocks. In each interval
$[N,16N]$, $N\ge2^{24}$, there are at least
$N/3200$ such ranks, in blocks of length at
least $N^{1-1/d}/1280$ (Theorem~\ref{br:main}).
At each selected rank $j$ the strict discrete comparison at every real order
$\sigma\ge0$ holds from the Weyl prediction for $j$ through
that for $j(1+N^{-1/d}/640)$. To measure the set of these
energies we need a bound on the deficit in the opposite
direction. Theorem~\ref{lc:main} gives a lower bound for the count in terms
of the heat loss at mean time $(d+2)/(12k^2)$.
Corollary~\ref{lc:all} bounds the absolute value of the normalized
deficit by $616D_U((d+2\sigma)/(12k^2))$ for every $\sigma\ge0$,
including the closed count at zero. The counting inequality at
every energy remains open.

\section{A Dirichlet test from projected plane waves}\label{fo:section}

We start from the two integrals in
\cite[Proposition~2.1 and (2.5)]{Sums}. The decomposition into
two nonnegative errors appears also in the proof of
\cite[Proposition~2.1]{FL}. We keep a single function
in $H^1_0(U)$ while estimating them. This will let us use the
Dirichlet resolvent on $U$ in the lower bound.

By dilation first take $k=1$. We use zero extensions and the
unitary Fourier transform with phase $e^{-ip\cdot x}$. Write
\[
 a(p)=(1-|p|^2)_+,\qquad b(q)=(|q|^2-1)_+,\qquad
 L=\int_{\mathbb R^d} a(p)\,dp=(2\pi)^d L_{1,d}.
\]
Let $Q$ project orthogonally onto the span of the Dirichlet
eigenfunctions $u_j$ with $\lambda_j<1$, taken orthonormal.
For $e_p(x)=e^{ip\cdot x}$ set $q_p=Q(e_p|_U)$ and
\[
        u=\frac1L\int_{|p|<1} a(p)e_{-p}q_p\,dp\in H^1_0(U).
\]
Indeed $e_p|_U$ varies continuously in $L^2(U)$ by finite volume,
$Q$ has finite rank with range in $H^1_0(U)$, and modulation
is strongly continuous there with uniformly bounded norm for
$|p|\le1$. Conjugation symmetry makes $u$ real.

Put $P(\xi)=\widehat{\mathbf1_U}(\xi)$ and
$v(p,\xi)=\widehat q_p(p+\xi)$. The identity for the two integrals
takes the form
\begin{align}
 L E_1(U,1)
 &=\iint_{\mathbb R^d\times\mathbb R^d}
 \big(a(p)|P(\xi)-v(p,\xi)|^2+b(p+\xi)|v(p,\xi)|^2\big)
                    \,dp\,d\xi . \label{fo:blocks}
\end{align}
In fact the first term integrated in $\xi$ is
$a(p)(|U|-\|q_p\|^2)$ by orthogonal projection, where
$\|q_p\|^2=(2\pi)^d\sum_{\lambda_j<1}|\widehat u_j(p)|^2$.
In the second term set $q=p+\xi$. Orthogonality in the input
frequency gives
\[
    \int_{\mathbb R^d}|\widehat q_p(q)|^2\,dp
            =(2\pi)^d\sum_{\lambda_j<1}|\widehat u_j(q)|^2 .
\]
Since $a-b=1-|\cdot|^2$, Plancherel gives \eqref{fo:blocks}.

For $\delta=|\xi|$ put
\[
 T(\xi)=\frac1L\int_{|p|<1}\frac{a(p)^2}{a(p)+b(p+\xi)}\,dp
      =1-\frac{J(\delta)}{L},\qquad
 J(\delta)=\int_{|p|<1}\frac{a(p)b(p+\xi)}{a(p)+b(p+\xi)}\,dp .
\]
Thus $0<T\le1$. Restrict \eqref{fo:blocks} to $|p|<1$ and expand.
For the linear and quadratic terms use Fourier transformation of
the defining average and Cauchy--Schwarz, respectively, to obtain
\begin{align*}
  \widehat u(\xi)&=\frac1L\int_{|p|<1}a(p)v(p,\xi)\,dp,\\
  \frac1L\int_{|p|<1}(a(p)+b(p+\xi))|v(p,\xi)|^2\,dp
                     &\ge \frac{|\widehat u(\xi)|^2}{T(\xi)} .
\end{align*}
Consequently
\begin{equation}\label{fo:avg}
 E_1(U,1)\ge\int_{\mathbb R^d}
   \left(|P(\xi)-\widehat u(\xi)|^2+
          \big(T(\xi)^{-1}-1\big)|\widehat u(\xi)|^2\right)d\xi .
\end{equation}
Minimizing the integrand separately at each frequency recovers
the scalar bound with multiplier $J/L$ in \cite[(2.9)--(2.10)]{Sums},
where $J$ is denoted by $W$. We will retain $u$ in \eqref{fo:avg}.

\subsection{A representation by chords}

The bound $T(\xi)^{-1}-1\ge(d+2)|\xi|^2/12$ for $d\ge2$ is
equivalent to \cite[Lemma~3.1(c)]{Sums}. We give a representation
that also permits averaging over the energy parameter.
For $\delta>0$ take a chord of the unit ball parallel to $\xi$
with half-length $h$. Use $x=\delta/h$ and denote the distance
from the forward endpoint in units of $h$ by $r$. After division
by $h^2$ the two weights are
\[
            r(2-r),\qquad (x-r)_+(2+x-r)
                   \qquad(0<r<2).
\]
Where the second is positive the sum is $x(2+x-2r)$.
The integral of $a$ along the chord is $4h^3/3$. Dividing the
chord contribution to $J$ by this integral and writing
$u=x^2/4$ for the scalar argument in the chord calculation gives
\begin{equation}\label{fo:chord}
 j(u)=\frac34\int_0^{\min(2,x)}
     \frac{r(x-r)}{x}
         \left(2-\frac{r(x-r)}{2+x-2r}\right)\,dr .
\end{equation}
Set $j(0)=0$. We have $0\le j\le1$, and $j$ is nondecreasing
because at each fixed point of the chord the second weight is
nondecreasing in the displacement.

Average with density proportional to $h^3$ times Lebesgue
measure in the perpendicular variables. For $d>1$ the variable
$w=h^2$ then has density proportional to
$w^{3/2}(1-w)^{(d-3)/2}$ by polar coordinates. Thus
\begin{equation}\label{fo:beta}
   T(\xi)=1-\mathbb E\, j\!\left(\frac{\delta^2}{4w}\right),
   \qquad w\sim\operatorname{Beta}\!\left(\tfrac52,\tfrac{d-1}2\right)
                     \quad(d>1).
\end{equation}
In dimension one use $w=1$ in the same formula.

\section{Comparison with Dirichlet heat loss}\label{ht:section}

\subsection{A sharp multiplier estimate for real parameters}

For a real parameter $a\ge1$ put
\[
 T_a(\delta)=1-\mathbb E\, j\!\left(\frac{\delta^2}{4w}\right),
 \qquad w\sim\operatorname{Beta}\!\left(\tfrac52,\tfrac{a-1}2\right)
\]
with $w=1$ at $a=1$. By \eqref{fo:beta}, $T_d(|\xi|)=T(\xi)$.
We use the real parameters when averaging over cutoffs.

\begin{lemma}\label{ht:multiplier}
For all $\delta\ge0$ and $a\ge1$,
\[
          T_a(\delta)^{-1}-1\ge \frac{a+2}{12}\delta^2 .
\]
The coefficient is optimal for this scalar inequality.
\end{lemma}

\begin{proof}
We first show that
\begin{equation}\label{ht:chord}
       j(u)\ge u(1-j(u))+\tfrac23 u^2 j'(u) \qquad (u>0).
\end{equation}
For $0<x\le2$ put $r=xt$ in \eqref{fo:chord} and average with the
substitution $t\mapsto1-t$. This gives, with $u=x^2/4$,
\[
 j(u)=u-u^2 K(u),\qquad
 K(u)=6\int_0^1 \frac{t^2(1-t)^2}{1-u(1-2t)^2}\,dt .
\]
Both $K$ and $K'$ are nondecreasing up to $K(1)=1/4$ and
$K'(1)=1/8$, by differentiation and monotone convergence.
Using $j'\le1-2uK$ shows that the left side of \eqref{ht:chord}
minus the right side is at least $u^2(1/3-K+uK/3)\ge0$.

For $x\ge2$ use the coordinate $t=1-r$ from the midpoint of the
chord. The first weight is $1-t^2$ and the sum is $x^2+2xt$.
Averaging with $t\mapsto-t$ gives
\[
 1-j(u)=u^{-1}B(1/u),\qquad
 B(v)=\frac3{16}\int_{-1}^1\frac{(1-t^2)^2}{1-vt^2}\,dt .
\]
Here $B$ and $B'$ are nondecreasing up to $B(1)=1/4$ and
$B'(1)=1/8$. Thus the two formulas for $j$ match in value and
derivative at one, and for $u\ge1$ we have
\[
 u(1-j)\le 1/4,\qquad u^2j'=B(1/u)+u^{-1}B'(1/u)\le3/8 .
\]
As $j\ge3/4$ this proves \eqref{ht:chord}.

Set $y=\delta^2/4>0$ and $f(w)=1-j(y/w)$. For $a>1$, integrating
the derivative of $w^{3/2}(1-w)^{(a-1)/2}f(w)$ gives
\[
 (a+2)\mathbb E f=3\mathbb E(f/w)+2\mathbb E((1-w)f').
\]
The endpoint values of the product vanish and $f'$ is bounded
at fixed $y$ by the large-$u$ formula. Since $f'=u j'(u)/w$
with $u=y/w$, we obtain
\[
 \frac{(a+2)y}{3}\mathbb E f
 =\mathbb E\!\left[u(1-j(u))+\tfrac23(1-w)u^2 j'(u)\right]
 \le\mathbb E j(u)=1-\mathbb E f
\]
by monotonicity and \eqref{ht:chord}. At $a=1$ use
\eqref{ht:chord} directly with $w=1$. This proves the bound,
including zero by continuity. Finally $j(u)\le u$ and
$j(u)/u\to1$ at zero, so
$(1-T_a(\delta))/y\to\mathbb E(1/w)=(a+2)/3$ by dominated
convergence. This gives optimality for the multiplier.
\end{proof}

\subsection{The Dirichlet comparison}

Let $A=-\Delta_U^D$ and let $\mathbf1$ denote the constant function
on $U$. For $s>0$ the loss
\begin{equation}\label{ht:loss}
 \begin{aligned}
 D_U(s)&=\min_{v\in H^1_0(U)}
                  \int_U\big(|1-v|^2+s|\nabla v|^2\big)\\
       &=|U|-\langle\mathbf1,(I+sA)^{-1}\mathbf1\rangle\\
       &=\int_0^\infty e^{-t}
         \big(|U|-\langle\mathbf1,e^{-tsA}\mathbf1\rangle\big)\,dt
 \end{aligned}
\end{equation}
is the heat content lost at an exponential time of mean $s$,
in expectation. The weak equation gives the minimizer
$v_s=(I+sA)^{-1}\mathbf1$ and the second line. The third follows
by the spectral theorem. The loss is strictly positive for
$|U|>0$, since the zero extension of a minimizer with zero
energy would have zero gradient and be zero in $L^2(\mathbb R^d)$.

\begin{theorem}\label{ht:comparison}
For every $d\ge1$, $0<|U|<\infty$ with $U$ open, $k>0$ and
$\sigma\ge1$, put $s_\sigma=(d+2\sigma)/(12k^2)$. Then for all $r>0$,
\begin{equation}\label{ht:bounds}
 D_U(s_\sigma)\le E_\sigma(U,k)
       \le (1+6s_\sigma/r)D_U(r).
\end{equation}
In particular $D_U(s_\sigma)\le E_\sigma(U,k)\le7D_U(s_\sigma)$.
\end{theorem}

\begin{proof}
At $\sigma=1$, $k=1$, use Lemma~\ref{ht:multiplier} in
\eqref{fo:avg} and Plancherel. The result is at least the
energy in \eqref{ht:loss} of the single Dirichlet function $u$
at $s_1$. This proves the first inequality by dilation.
Minimizing over the whole space instead would give the
free resolvent in \cite[(1.3)]{Sums} at order one. For $\sigma>1$ the time
$(d+2\sigma)/(12k^2)$ is larger than the time $(d+2)/(12k^2)$ there.
The Dirichlet condition retains the effect of removed sets
of zero volume but positive $H^1$ capacity. Indeed, let $K$
be such a compact subset of $U$. The minimizer in \eqref{ht:loss}
is smooth and strictly positive in the interior by the elliptic
equation and the maximum principle. If it belonged to
$H^1_0(U\setminus K)$, subtracting smooth compact approximants
there and multiplying by a fixed smooth interior cutoff divided
by the minimizer would give smooth functions equal to one near
$K$ tending to zero in $H^1$, contrary to positive capacity.
Thus the minimum strictly increases on removing $K$, by
attainment and uniqueness. A relatively closed slit of positive
capacity contains such a compact subset by exhaustion.

For $\sigma>1$ the beta integral applied to each eigenvalue yields
\begin{equation}\label{ht:iteration}
 E_\sigma(U,k)=\mathbb E\,E_1(U,k\sqrt X),\qquad
 X\sim\operatorname{Beta}(d/2+2,\sigma-1).
\end{equation}
We average before minimizing. Write $u_X$ for the test in
Section~\ref{fo:section} at cutoff $k\sqrt X$, using the projection
below $k^2 X$ and probability weight proportional to
$(k^2 X-|p|^2)_+\,dp$. This is a measurable $H^1_0(U)$-valued
function of $X$, since the projection is constant between
successive eigenvalue thresholds and the integral there depends
continuously on the cutoff. Its $L^2$ norm is at most $|U|^{1/2}$
and its gradient norm is at most $2k|U|^{1/2}$, by the spectral
bound on the projection range and the derivative of the
modulating exponential. Thus $u_*=\mathbb E u_X\in H^1_0(U)$.

At this cutoff the integrand in \eqref{fo:avg} equals
\[
 |P|^2-2\operatorname{Re}(\overline P\,\widehat u_X)
                  +|\widehat u_X|^2/T_X,\qquad
 T_X=T_d(|\xi|/(k\sqrt X)).
\]
The expectation of the last term is at least
$|\widehat u_*|^2/\mathbb E T_X$ by Cauchy--Schwarz.
The Fourier transforms here commute with averaging in $L^2$,
and the nonnegative quadratic term is integrable by the
displayed bounds and \eqref{fo:avg}. With $w$ from
\eqref{fo:beta} independent of $X$, the product $Xw$ has law
$\operatorname{Beta}(5/2,(d-1)/2+\sigma-1)$, also when $d=1$.
Indeed the integer moments multiply, and polynomials are
dense in the continuous functions on $[0,1]$. Therefore
\[
  \mathbb E T_X=T_{d+2\sigma-2}(|\xi|/k),\qquad
          (\mathbb E T_X)^{-1}-1\ge s_\sigma|\xi|^2
\]
by Lemma~\ref{ht:multiplier}. Using Plancherel again gives the
energy of $u_*$ at $s_\sigma$ as a lower bound.

For the reverse comparison take $v=v_r$, which lies between
zero and one by truncation in \eqref{ht:loss}. Put
$z=r/(6s_1)$ and $w=\min(1,\sqrt{1+z}\,v)\in H^1_0(U)$.
Then
\[
 1-w^2\le(1+1/z)(1-v)^2,\qquad
 6s_1|\nabla w|^2\le(1+1/z)r|\nabla v|^2 .
\]
In the unclipped range the difference of the right and left
sides in the first inequality is $(1-(1+z)v)^2/z$.
The second follows from the Sobolev chain rule.
Integrate the Rayleigh forms of $w e_p$ over $|p|<k$
with measure $dp/(2\pi)^d$. The resulting trial operator is
a positive contraction by Plancherel and $0\le w\le1$.
Expansion in Dirichlet eigenfunctions and omission of
negative summands give
\[
 \operatorname{Tr}(k^2-A)_+\ge L_{1,d} k^{d+2}\int_U w^2
                        -L_{0,d} k^d\int_U |\nabla w|^2 .
\]
As $L_{0,d}/(k^2 L_{1,d})=6s_1$, this proves the upper bound
for $\sigma=1$. Average at fixed $r$ in \eqref{ht:iteration},
using $\mathbb E(1/X)=(d+2\sigma)/(d+2)$, to conclude.
\end{proof}

\begin{corollary}\label{ht:trace}
For every $d\ge1$, every open $U\subset\mathbb R^d$ of finite positive volume and every $t>0$,
\[
 D_U(t/6)\le |U|-(4\pi t)^{d/2}\operatorname{Tr}e^{-tA}
                                      \le7D_U(t/6).
\]
\end{corollary}
\begin{proof}
Take $k^2=\sigma/t$ and let $\sigma\to\infty$.
Then $s_\sigma\to t/6$ and $D_U$ is continuous there by
\eqref{ht:loss}. Stirling's formula gives
$(L_{\sigma,d} k^d)^{-1}\to(4\pi t)^{d/2}$.
The summands $(1-t\lambda_j/\sigma)_+^\sigma$ increase to
$e^{-t\lambda_j}$, so the claim follows by monotone convergence.
\end{proof}

\section{An upper bound for the count by translation differences}
\label{geo:section}

For a finite-measure set $U$ write $g_U(q)=|U\triangle(U+q)|$.
We use the phase comparison of \cite[Proposition~2.3]{Phase},
based on Blanchi's method \cite[Lemma~4 and Proposition~5]{Blanchi}.
The idea of using
longitudinal energy to handle the singularity on the exterior
side of the transverse frequency sphere comes from
\cite[Lemma~A3.1]{Phase}. Lemmas~A3.2 and~A3.3 there use a
commutator for the trace and a singular value estimate on
weighted inputs. Here we apply the joint restriction to the
commutator of the free multiplier with a section indicator.
This permits a direct estimate on arbitrary measurable sections
without approximation by more regular sets.

\begin{lemma}\label{geo:count}
Let $U\subset\mathbb R^d$ be open of finite volume,
$d\ge2$, and let $e$ be any unit vector. There is a dimensional
constant $c(d)$ such that for all $E>0$,
\begin{equation}\label{geo:shift}
 d_U(E):=L_{0,d}|U|E^{d/2}-N_U(E)
 \ge -c(d) E^{d/2}\sup_{q\perp e,\ |q|\le E^{-1/2}}g_U(q).
\end{equation}
Here $g_U(q)=|U\triangle(U+q)|$, and $N_U(E)$ counts the eigenvalues $\lambda_j\le E$.
\end{lemma}

\subsection{Three Fourier estimates}

Work at energy one. Use the coordinate $t$ along $e$ and
$n=d-1$ transverse variables. Write $F$ for the transverse
Fourier multiplier with symbol $f(p)=\sqrt{(1-|p|^2)_+}$,
$P$ for the frequency projection to $|p|<1$, $M=I-P$.
For a transverse set $S$ of finite measure let $\chi=\mathbf1_S$,
$C=[F,\chi]$, $J$ restriction to $S$, $T=JFJ^*$ and set
\[
       B(S)=\int_{\mathbb R^n}\min(1,|z|^{3/2})|\widehat\chi(z)|^2\,dz .
\]
Fourier transforms are unitary. With $\delta(p)=|1-|p|^2|$,
we claim
\begin{equation}\label{geo:three}
 \|C\delta(D)^{-1/4}\|_{\rm HS}^2+
                \operatorname{Tr}(JMJ^*T)\le C_n B(S) .
\end{equation}
The first operator is initially defined on frequencies bounded
away from the sphere. Its squared kernel integral in frequency
is the integral of $(2\pi)^{-n}|\widehat\chi(z)|^2$ times
\[
           I(z)=\int_{\mathbb R^n}
                \frac{|f(p+z)-f(p)|^2}{\sqrt{\delta(p)}}\,dp .
\]
For $a=|z|<1/8$, in the shell $\big||p|-1\big|\le 2a$
the numerator is $O(a)$ and the integral of the weight there is
$O_n(\sqrt a)$. Farther inside, the squared difference is at most
$C a^2/(1-|p|)$ by differentiation. Integration against the
weight costs $O_n(a^{3/2})$. Farther outside both terms vanish.
For larger $a$ the integral is uniformly bounded since the
integrand is supported on two unit balls and the weight is
bounded off a fixed neighborhood of its integrable singularity.
For the trace use
$\operatorname{Tr}(JMJ^*T)=\|M\chi F^{1/2}\|_{\rm HS}^2$.
The factor in place of $I(z)$ is
$\int_{|p+z|>1} f(p)\,dp$. For small $a$ it is supported in
the inner shell of thickness $a$ where $f\le C\sqrt a$.
This proves \eqref{geo:three}.

For an explicit bound let $I_-(z)$ and $I_+(z)$ be the parts
of $I(z)$ over $|p|<1$ and $|p|>1$ respectively. Put
\[
 I_0(z)=\int_{|p+z|>1}f(p)\,dp,\qquad
 W_n(z)=3I_-(z)+\tfrac{9\pi}{8} I_+(z),\qquad
 J_n=\int_{\mathbb R^n} f(p)\,dp=(2\pi)^n\pi L_{0,d}.
\]
The functions $I_\pm$ are continuous by dominated convergence
on bounded sets of displacements. The preceding estimates give
$0\le W_n(z)\le C_n\min(1,|z|^{3/2})$.

For the actual sections $S=U_t$, Fubini gives
\begin{equation}\label{geo:average}
           \int B(U_t)\,dt\le C_n
                   \sup_{q\perp e,\ |q|\le1}g_U(q).
\end{equation}
Indeed averaging $|e^{ip\cdot q}-1|^2$ over the transverse ball
$|q|\le R$ gives a dimensional positive lower bound on
$|p|\ge1/R$, by scaling, continuity and decay of the Fourier
transform of the ball. Plancherel for indicator differences
therefore bounds the integrated tail of $|\widehat{\mathbf1_{U_t}}|^2$
above $1/R$ by $C_n\lceil R\rceil$ times the right-hand supremum,
using subadditivity of the $L^1$ differences under subdivision.
Use $R=1$ and then $R=2^{j+1}$ on the shells
$2^{-j-1}\le |p|<2^{-j}$, $j\ge0$. The sum converges because
the weight is at most $2^{-3j/2}$ there.

\subsection{The joint estimate and the speed}

Assume first $U$ bounded. Use real smooth compact trials on $U$
spanning a finite-dimensional space $\mathcal V$ strictly negative
for $\int(|\nabla u|^2-|u|^2)$. Subdivide a bounded interval
containing their supports in its interior into intervals $I$
shorter than half the common distance to $U^c$. On each take
$S=U_{t_I}$ at a representative height. Then the transverse
projection of the supports over the closed interval has positive
margin in $S$. Operators involving $S$ below are fixed on each $I$.
All inputs are extended by zero before applying free multipliers.

For $\gamma=2/3$ impose at most $C_n\sum_I |I|B(S)$ real linear
conditions on the full trials so that
\begin{equation}\label{geo:joint}
      \tfrac32\sum_I\int_I\|CMu\|^2\,dt
        \le\gamma\big(\|M\partial_tu\|^2+
                       \|\delta(D)^{1/2}Mu\|^2\big).
\end{equation}
In fact use the full Fourier input
$(\omega^2+\delta(p))^{1/2}\mathbf1_{\{|p|>1\}}\widehat u(\omega,p)$.
The map to $CMu$ on $I$, in transverse Fourier coordinates,
has kernel
\[
   \frac{\mathbf1_I(t)e^{it\omega}}{\sqrt{2\pi}}\,
   \frac{C(q,p)\mathbf1_{\{|p|>1\}}}{\sqrt{\omega^2+\delta(p)}} .
\]
Here $C(q,p)$ denotes the Fourier kernel of $C$ for the chosen
section. Integrating first in $\omega$ gives squared
Hilbert--Schmidt norm
\[
 \frac{|I|}{2\pi}
  \int_{|p|>1}\int_{\mathbb R^n}
   |C(q,p)|^2\,\frac{\pi}{\sqrt{\delta(p)}}\,dq\,dp
 \le C_n|I| B(S),
\]
where the joint map takes values in the orthogonal sum of
the outputs over $I$. Thus remove
the right singular vectors of the joint map above
$\sqrt{2\gamma/3}=2/3$. The singular spaces are invariant
under the conjugations corresponding to real functions since
the multipliers are real and even and $\chi$ is real. Thus a
basis fixed by conjugation imposes just the complex dimension
in real conditions. The squared norm above is
\[
   \frac{|I|}{2(2\pi)^n}\int_{\mathbb R^n}
                  I_+(z)|\widehat\chi(z)|^2\,dz.
\]
Hence $\pi$ times the number of conditions imposed is at most
the sum of these integrals with prefactor $9\pi|I|/(8(2\pi)^n)$.
The identity of the map on these inputs follows first after
truncating frequencies away from the sphere and infinity and
then by $L^2$ convergence. In particular no integrability at
infinity is assumed of the reciprocal weight alone.

Write $u^0=J^*u$ for a transverse vector extended by zero.
On $H^1_0(S)$ put
\[
 K=I-\gamma JMJ^*,\qquad
 L'[u]=\|u\|^2-\|\nabla u\|^2+
       \gamma\|\delta(D)^{1/2} M u^0\|^2-\tfrac32\|CMu^0\|^2 .
\]
The integrated form $K[\partial_tu]-L'[u]$ is no larger
than the original form on the retained trials by
\eqref{geo:joint}. Since $Cu^0=(1-\chi)Fu^0$, Plancherel gives
\begin{align*}
 (L'-T^2)[u]&=\|Cu^0\|^2-(1-\gamma)\|\delta(D)^{1/2}M u^0\|^2
                                      -\tfrac32\|CMu^0\|^2\\
   &\le\|MCPu^0\|^2+3\|PCPu^0\|^2 .
\end{align*}
Indeed $MCM=0$ and the $P$ output is estimated by
$\|v+w\|^2\le3\|v\|^2+\tfrac32\|w\|^2$.
Since $T[u]=\|\delta(D)^{1/4}Pu^0\|^2$, apply the singular
value bound to the column with entries $MCP$ and $\sqrt3 PCP$,
weighted on the input by $\delta(D)^{-1/4}$. The map
$u\mapsto\delta(D)^{1/4}Pu^0$ is injective on any strictly
positive subspace for $L'-T^2-sT$ when $s\ge0$. Its image
has dimension at most the number of singular values of the
column above $\sqrt{s}$. Integrating gives
\begin{equation}\label{geo:index}
 \int_0^\infty n_+(L'-T^2-sT)\,ds
 \le (2\pi)^{-n}\int_{\mathbb R^n}
             (3I_-(z)-2I_0(z))|\widehat\chi(z)|^2\,dz ,
\end{equation}
where $n_+$ denotes the strict positive index on the form
domain. In fact $MCP=-M\chi F$ contributes $I_0$, and
the second entry contributes $3(I_--I_0)$ to the squared
Hilbert--Schmidt norm.

In the argument of \cite[Proposition~2.3]{Phase}, $\pi$ times the dimension of the retained trial space is
bounded by the sum of the interval lengths times their phase speeds, plus the junction costs at the cuts.
For completeness we show that with the kinetic form $K$ the phase speed on each interval is
bounded above by
\[
       \operatorname{Tr}T+2\operatorname{Tr}(JMJ^*T)
                          +\int_0^\infty n_+(L'-T^2-sT)\,ds .
\]
We detail the adaptation of \cite[Lemma~A3.1]{Phase} because
we use the entire exterior and a larger $\gamma$. Here
$K\ge I/3$ and the unbounded multiplier in $L'$ gives a continuous
form on $H^1_0(S)$. Thus, after the joint restriction, piecewise
linear interpolation of a basis on sufficiently fine meshes
preserves strict negativity and the original cut traces.

On each interval enlarge the span of the nodal slices as in
\cite[Proposition~2.3]{Phase} to a space $X\subset H^1_0(S)$.
Include $L^2$ approximants to the first $l$ eigenvectors of $T$
in decreasing order of positive eigenvalues, or all if fewer.
For the projection $Q_X$ onto $X$, choose them so that
$\|(I-Q_X)T\|$ is at most the first omitted eigenvalue (zero
if exhausted) plus $l^{-2}$. Let $\rho$ be the maximum of these
bounds over the finite list of intervals. With subscripts for
compressions we have
\[
 D_X=T_X+\rho I,\qquad D_X^2\ge(T^2)_X,\qquad
                          \rho\dim X\longrightarrow0 .
\]
Indeed the loss in squaring has norm at most $\rho^2$,
$\dim X\le l+O(1)$ and $l\rho\to0$ by summability.

Changing positions by $K_X^{1/2}$ gives the Euclidean kinetic
form and conjugates both $D_X$ and $L'_X$ by $K_X^{-1/2}$ on
both sides. By congruence the index in the finite phase formula
is that of
\[
 L'_X-D_X K_X^{-1}D_X-sD_X\le (L'-T^2-sT)_X .
\]
The scalar inequality $(1-2t/3)^{-1}\le1+2t$ for $0\le t\le1$
gives $I\le K_X^{-1}\le I+2(JMJ^*)_X$. Hence the metric trace
is at most
\[
   \operatorname{Tr}T+2\operatorname{Tr}((JMJ^*)_XT_X)
                                      +3\rho\dim X.
\]
Here $\operatorname{Tr}((JMJ^*)_X T_X)\to\operatorname{Tr}(JMJ^*T)$
since $Q_XTQ_X\to T$ in trace
norm by approximation on each fixed spectral list and summability
of the tail. For the inclusion $i$ of the physical trace space
at a cut, pullback of the conjugated metric by $K_X^{1/2}i$
gives $i^*D_Xi$. The same pullback acts on the stationary endpoint
form, preserving the generalized eigenvalues. The two metrics
on the trace space are therefore the compression of the same
$F$ plus the same regularization. This gives zero junction cost.
Passing to the limit proves the speed bound.

The kinetic trace adds $2I_0$ to the weight in
\eqref{geo:index}, exactly cancelling its last term.
Including the dimension loss, and using
$\operatorname{Tr}T=\pi L_{0,d}|S|$ by the plane-wave formula,
we obtain
\[
 \pi\dim\mathcal V\le
 \sum_I |I|\left(\pi L_{0,d}|S|+(2\pi)^{-n}
       \int_{\mathbb R^n}W_n(z)|\widehat\chi(z)|^2\,dz\right).
\]
Select the representatives before imposing the joint conditions,
with the measurable expression in parentheses at most its interval
average. Integrate over the entire line and use Plancherel in
the axial variable. With $\xi_\perp$ the transverse projection,
density of compact trials and dilation by $\sqrt E$ give
\begin{equation}\label{geo:weighted}
 -d_U(E)\le L_{0,d} E^{d/2}\int_{\mathbb R^d}
  \frac{W_n(\xi_\perp/\sqrt E)}{J_n}
                      |\widehat{\mathbf1_U}(\xi)|^2\,d\xi ,
\end{equation}
initially for the strict count. At energy one,
$W_n(z)\le C_n\min(1,|z|^{3/2})$ and \eqref{geo:average}
give \eqref{geo:shift}, which scales as stated.
For unbounded $U$ exhaust by intersection with growing balls.
Compact trials eventually fit, indicators converge in $L^2$
and translation differences converge uniformly since their
changes are at most twice the discarded volume.
Passing down in energy to obtain the closed count uses bounded
continuity of $W_n$ in \eqref{geo:weighted} and continuity of
translations in $L^1$ in \eqref{geo:shift}.

\section{A dimension-independent estimate for the count}\label{un:section}
\begin{lemma}\label{un:count}
Let $d\ge2$ and let $U\subset\mathbb R^d$ be open of finite positive volume. For $0<E\le1$ we have
\begin{equation}\label{un:error}
      d_U(E)\ge-C_d\,L_{0,d}E^{(d-1)/2}E_1(U,1),\qquad
                  C_d=12+32\sqrt{\frac{2d}{d+2}}<58 .
\end{equation}
\end{lemma}

\begin{proof}
Use the notation of Section~\ref{geo:section}, with $n=d-1$.

\emph{One-dimensional integral bounds.}
Along a frequency chord parallel to $z$ of half-length $h$,
the integrals $I_-,I_+,I_0$ and $J_n$ have the common factor $h^2$
times their one-dimensional integrals at displacement $x=|z|/h$.
Indeed $f$ and $\sqrt{\delta}$ scale by $h$ and so does the
length element. For the outer integral include the rest of
the line beyond the chord. Lines missing the ball contribute
zero. We prove in one dimension that
\begin{equation}\label{un:oned}
       3I_-(x)+\tfrac{9\pi}{8} I_+(x)
                   \le 6\pi\frac{x^{3/2}}{1+x^{3/2}}\qquad(x\ge0).
\end{equation}
For $0<x<2$, expansion of the square gives
\[
     I_-(x)=I_0(x)+2x\sqrt{2x-x^2}-x^2\arccos(x-1).
\]
In fact the common part of the two intervals is $(-1,1-x)$,
where $f(p+x)^2=f(p)^2-2xp-x^2$. The derivative of $I_-$ is
$4\sqrt{2x-x^2}-2x\arccos(x-1)\ge0$, by
$2\tan(\theta/2)\ge\theta$ for $\theta=\arccos(x-1)$.
Thus $I_-\le\pi/2$, its value for $x\ge2$.
Putting $p=-1-t$ in the outer integral gives, for $0<x\le2$,
\[
 I_+(x)=\int_0^x\frac{(x-t)(2-x+t)}{\sqrt{2t+t^2}}\,dt
     \le\frac{4\sqrt2}{3}x^{3/2}(1-2x/5)
\]
by replacing the denominator by $\sqrt{2t}$. For $x\ge2$ the
integral decreases since at each $p+x\in(-1,1)$ its denominator
increases.

For $0<x\le1$ use $I_0(x)\le (2\sqrt2/3)x^{3/2}$ by integrating
$\sqrt{2t}$ at depth $t$ from the right endpoint. Use also
$\sqrt{2-x}\le\sqrt2-x/(2\sqrt2)$ and
$\sqrt x\arccos(x-1)\ge\pi x/2$. The left side of
\eqref{un:oned} divided by $x^{3/2}$ is at most
\[
 8\sqrt2+3\pi\sqrt2/2
       -(3/\sqrt2+3\pi/2+3\pi\sqrt2/5)x\le 18-9.4x.
\]
Multiply by $1+x^{3/2}\le1+(x+x^2)/2$ to obtain at most
$18+4.3x^2-4.7x^3<6\pi$, by maximizing the cubic.
For $1\le x\le1.1$ the upper bound on $I_+$ is at most $1.3$,
so the left side of \eqref{un:oned} is below $3\pi$.
For $x\ge1.1$ use $I_+\le1.4$ from the maximum at $3/2$ of the
bound on $(0,2]$. The left side is now at most $3.075\pi$ and
the right side exceeds $3.1\pi$. This proves \eqref{un:oned}.

\emph{Averaging the scales.}
The chord integral $J_1$ is $\pi/2$. Averaging with weight
proportional to $h^2$ gives $h^2$ the beta law with parameters
$2,(n-1)/2$ when $n>1$ and $h=1$ for $n=1$. Thus
$\mathbb E h^{-2}=(n+1)/2=d/2$. Put
$g(t)=t^{3/4}/(1+t^{3/4})$ for $t\ge0$. By concavity of $g$,
$W_n(z)$ is at most $12J_n g(d|z|^2/2)$.

We use the probability measure
\[
     d\rho(r)=\frac{\sin(\pi\alpha)}{\pi}
          \frac{r^{\alpha-1}\,dr}
               {1+2r^\alpha\cos(\pi\alpha)+r^{2\alpha}},
        \qquad r>0,\quad\alpha=3/4 .
\]
It satisfies
\begin{equation}\label{un:mix}
       g(t)=\int_0^\infty\frac{t}{t+r}\,d\rho(r),\qquad
       \int_0^\infty r^{-1/2}\,d\rho(r)=\frac8{3\sqrt3}.
\end{equation}
For the first identity apply Cauchy's formula to
$z^{\alpha-1}/(1+z^\alpha)$ on the plane cut along the negative
real axis, with principal powers. The small and large circle
contributions tend to zero by the bounds $O(|z|^{\alpha-1})$
and $O(|z|^{-1})$, respectively. The negative imaginary part
on the upper lip at $-r$, divided by $\pi$, is the displayed
density, giving the formula after multiplication by $t>0$.
Letting $t$ increase to infinity proves normalization.
Integrating the first identity against $t^{-3/2}\,dt/\pi$
and using the beta integral gives the second, since
$1/(\alpha\sin(\pi/(2\alpha)))=8/(3\sqrt3)$.

Therefore \eqref{geo:weighted} implies
\[
   -d_U(E)\le12 L_{0,d} E^{d/2}\int_{\mathbb R^d}
          g\!\left(\frac{d|\xi_\perp|^2}{2E}\right)
                     |\widehat{\mathbf1_U}(\xi)|^2\,d\xi ,
\]
where $\xi_\perp$ is the transverse projection.

Put $s=(d+2)/12$ and define
\[
  B(t)=\int_{\mathbb R^d}\frac{st^2|\xi_\perp|^2}{1+st^2|\xi_\perp|^2}
                            |\widehat{\mathbf1_U}(\xi)|^2\,d\xi .
\]
Then $B(1)\le E_1(U,1)$ by scalar minimization in \eqref{fo:avg}
and Lemma~\ref{ht:multiplier}. Also $B(t)\le\lceil t\rceil B(1)$
for $t>0$. Indeed $2B(t)=\mathbb E\,g_U(tZ)$ for a transverse
Gaussian $Z$ of covariance $2sX I$ conditional on a unit-mean
exponential variable $X$, by Plancherel. Subdivide an integer
multiple of the shift and telescope the $L^1$ differences, then
use monotonicity of $B$.

By \eqref{un:mix} the integral in the count bound equals
\[
 \int_0^\infty B\!\left(\sqrt{\frac{6d}{(d+2)Er}}\right)d\rho(r)
 \le \left(1+\sqrt{\frac{6d}{(d+2)E}}\,\frac8{3\sqrt3}\right) E_1(U,1).
\]
This proves \eqref{un:error} for $E\le1$.
\end{proof}
\section{An interval below order one}\label{ht:subunit}

\begin{theorem}\label{ht:below}
For $\sigma_*=19/20$ and $c=1/100$, for every dimension $d\ge1$,
every open $U\subset\mathbb R^d$ of finite positive volume,
every $k>0$ and $\sigma_*\le\sigma\le1$,
\begin{equation}\label{ht:subbound}
 E_\sigma(U,k)\ge c E_1(U,k)
             \ge c D_U\!\left(\frac{d+2}{12k^2}\right)>0.
\end{equation}
\end{theorem}
\begin{proof}
Take $k=1$ by dilation, $\nu=d/2$, $e_1=E_1(U,1)$ and
$h=(\nu+1)^{-1}=L_{1,d}/L_{0,d}$. For $0<E\le1$ we have
\[
 H(E)=\int_0^E d_U(t)\,dt
       = L_{1,d}E^{\nu+1}E_1(U,\sqrt E)
       \le 7L_{1,d}E^\nu e_1 .
\]
Indeed use Theorem~\ref{ht:comparison} at fixed $r=(d+2)/12$.
For $0<\sigma<1$ and $w(E)=\sigma(1-E)^{\sigma-1}$ we have
\[
 L_{\sigma,d}E_\sigma(U,1)=\int_0^1 w(E)d_U(E)\,dE,\qquad
 L_{\sigma,d}/L_{0,d}\le h^\sigma ,
\]
by the beta integral and Jensen on the unit ball, respectively.
When $d=1$ interval counting gives $d_U\ge0$, so $w\ge\sigma$
yields the sufficient lower bound $\sigma h^{1-\sigma} e_1$ on
$E_\sigma(U,1)$.

For $\nu\ge1$ put $a=1/10$ and $b=w(1-ah)$. Integrating by parts,
\begin{align*}
 \int_0^1\min(w,b)d_U(E)\,dE
 &= bH(1)-\int_0^{1-ah}w'(E)H(E)\,dE\\
 &\ge bL_{1,d} e_1\big(1-7(1-\sigma)I\big),\qquad
 I=\int_0^{1-ah}\frac{E^\nu}{1-E}\,dE .
\end{align*}
For $J(\nu)=\int_0^1(1-E^\nu)/(1-E)\,dE$ we have $J(1)=1$ and
\[
 J'(\nu)\ge\frac1{\nu+1}+\frac1{2(\nu+1)(\nu+2)}
          \ge\frac1{\nu+1}+\frac1{3(\nu+1)^2}
\]
by $-\log E\ge1-E+(1-E)^2/2$. The integrand defining $J$
is at most $\nu$ by convexity. Thus
\[
 I\le \log(1/(ah))-J(\nu)+a(1-h)
    \le \log20-1-\tfrac13(\tfrac12-h)+a(1-h)
    <1.934+0.234h.
\]
The remaining weight $(w-b)_+$ has integral $(1-\sigma)(ah)^\sigma$.
Using Lemma~\ref{un:count} on it gives
\[
 L_{\sigma,d} E_\sigma(U,1)
 \ge b L_{1,d} e_1
 \left[1-(1-\sigma)\left(7I+\frac{aC_d}{\sigma}\right)\right].
\]
Since $C_d=12+32\sqrt{2}\sqrt{1-h}\le57.3-22h$, for
$19/20\le\sigma<1$ we have
\[
    7I+\frac{aC_d}{\sigma}
       \le 7(1.934+0.234h)+\frac{2}{19}(57.3-22h)<19.57 .
\]
The bracket is greater than $0.02$, and
$b L_{1,d}/L_{\sigma,d}\ge\sigma a^{\sigma-1}\ge19/20$.
This proves the result including $\sigma=1$ by
Theorem~\ref{ht:comparison}.
\end{proof}

\section{Comparison with the discrete Weyl sequence}\label{ds:section}

Recall that for real $t\ge0$
\[
        P_t=\left(\frac{t}{L_{0,d}|U|}\right)^{2/d}.
\]
The sum of $(k^2-P_j)_+^\sigma$ over positive integers $j$ is at
most its integral over $t\ge0$, which is the semiclassical term.
The discrete estimate for $\sigma\ge1$ follows from the sum
inequalities of \cite[Theorem~1.4 and Corollary~1.7]{Sums}.
Here we extend the discrete comparison to an interval of
orders below one.

\begin{theorem}\label{ds:main}
For $d\ge2$,
every open $U\subset\mathbb R^d$ of finite positive volume,
every $k>0$ and every $\sigma\ge19/20$,
\begin{equation}\label{ds:ineq}
       \sum_{j\ge1}(k^2-\lambda_j(U))_+^\sigma
                  \le\sum_{j\ge1}(k^2-P_j)_+^\sigma .
\end{equation}
The inequality is strict whenever $k^2>P_1$.
\end{theorem}

\begin{proof}
Write $\nu=d/2$ and
$B_R$ for the centered ball with $|B_R|=|U|$.

\emph{A volume bound.}
For every $s>0$,
\begin{equation}\label{ds:volume}
       \frac{D_U(s)}{|U|}\ge\frac{D_{B_R}(s)}{|B_R|}
           >\frac{d}{\nu+\sqrt{\nu^2+R^2/s}} .
\end{equation}
For the first inequality rearrange a nonnegative test for
\eqref{ht:loss} by Schwarz symmetrization after zero extension.
Its first two moments are preserved and the gradient norm
does not increase by the P\'olya--Szeg\H o inequality. The
rearranged function is supported in the closed ball, hence
belongs to $H^1_0(B_R)$ by inward dilation and smoothing.
For the strict bound take $w=1-v_s$ on the ball, of trace
one, and choose $\beta>0$ with
$R^2\beta^2+d\sqrt s\,\beta=1$. Expanding the square and
integrating the cross term gives
\[
 \int_{B_R}(w^2+s|\nabla w|^2)
  = d\sqrt s\,\beta |B_R|
     +\int_{B_R}\left(|\sqrt s\,\nabla w-\beta xw|^2
                      +\beta^2(R^2-|x|^2)w^2\right).
\]
The last integral is positive since $w$ has trace one.
Solving for $\beta$ proves \eqref{ds:volume}.

\emph{Normalization and two errors.}
Take $k=1$ by dilation, $19/20\le\sigma\le1$, and write
\[
 \delta=1-\sigma,\quad h=(\nu+1)^{-1},\quad M=L_{0,d}|U|,
 \qquad X=hM,\qquad A=L_{1,d} E_1(U,1).
\]
Here $A$ denotes a number. Put $x_j=(1-P_j)_+$,
$y_j=(1-\lambda_j(U))_+$, $n=\#\{j:y_j>0\}$ and
$G_\sigma=\sum_j(x_j^\sigma-y_j^\sigma)$.
If $n=0$ then $G_\sigma\ge0$ with strict inequality for
$1>P_1$. For $1\le n\le d$ we have
termwise comparison by \cite[Lemma~5.4]{Sums}, strict for the
first term since the Faber--Krahn bound there gives
$\lambda_1(U)\ge\nu^{1/\nu}P_1$ for $d\ge3$ and
$R^2\lambda_1(U)>4\sqrt2$ for $d=2$. Thus assume $n>d$.

We use the bound
\[
 N_U(E)\le \tfrac{25}{19}M E^\nu\qquad(E>0).
\]
Indeed the rank estimate in \cite[Theorem~1]{Blanchi}
is $\lambda_j\ge R_d^{2/d}P_j$, so the count has factor
$1/R_d$. The gamma log-convexity estimate following that theorem yields
$R_d\ge\sqrt{\pi/2}\,(d/(d+1))^{d/2}
>\sqrt{\pi/(2e)}>19/25$.
By the trapezoid bound for the convex function $(1-P_t)_+$,
the integral over $t\ge0$ minus the sum over positive integers
is at most $1/2$. For the power $\sigma$, write
$x^\sigma=\sigma x+(x^\sigma-\sigma x)$ on $[0,1]$.
The term in parentheses increases from zero to $\delta$,
so its integral minus sum costs at most $\delta$. Consequently
\begin{equation}\label{ds:integral}
       G_\sigma\ge L_{\sigma,d}E_\sigma(U,1)-(1+\delta)/2 .
\end{equation}

We also use
\begin{equation}\label{ds:power}
       G_\sigma\ge G_1-0.02 n,\qquad
       h^\delta G_\sigma\ge G_1-0.063 X .
\end{equation}
Indeed for $0\le z\le1$ one has
$0\le z^\sigma-z\le\delta z^\sigma|\log z|\le\delta/(e\sigma)$,
with the limiting value at zero. This proves the first inequality.
For the second apply this bound at $z=y_j/h$ when $y_j\le h$.
Above $h$ the change from $y_j$ to $h^\delta y_j^\sigma$
is nonpositive. For $x_j>h$ the loss
$x_j-h^\delta x_j^\sigma$ is at most
$\delta x_j\log(x_j/h)\le\delta x_j^2/(eh)$, and below $h$
there is no loss. Since
$\sum_j x_j^2\le 2M/((\nu+1)(\nu+2))\le2h X$, the two errors
total at most $\delta X(25/(19e\sigma)+2/e)<0.063 X$.

\emph{The volume scale.}
For $t>0$ write
\[
       B(t)=\frac{d}{\nu+\sqrt{\nu^2+3(d+2)t^{2/d}}}.
\]
We have $R^2P_t=4\Gamma(\nu+1)^{2/\nu}t^{2/d}$ and
$\Gamma(\nu+1)^{1/\nu}\le(\nu+1)/2$ for $\nu\ge1$ by the
proof of \cite[Lemma~5.3]{Sums}. As $P_M=1$, we have
$A\ge X B(M)$ by Theorem~\ref{ht:comparison} and
\eqref{ds:volume}. For $X\ge9/2$ this gives
\[
       A\ge Y:=\frac{\sqrt{1+24X}-1}{12},\qquad X=Y(1+6Y)
\]
since $M^{2/d}\le M$ and $3(d+2)M\le24\nu^2 X$.
For $9/2\le X\le6$ we have $Y>1/2+0.063 X$ by concavity
and the two endpoint values. Thus $G_1\ge A-1/2>0.063 X$
by \eqref{ds:integral}, and \eqref{ds:power} suffices.

\emph{The range $X\ge6$.}
Here $Y>0.9$. We repeat the last integral estimate of
Theorem~\ref{ht:below} with $0<a\le1$ and with any $C$
satisfying $d_U(E)\ge-C L_{0,d}E_1(U,1)$ on $(0,1]$.
Besides the choice $C=C_d$ of Lemma~\ref{un:count}
we may use $C=6(1+6Y)/19$ since
$d_U(E)\ge-6M/19$ by Blanchi's estimate and $A/X\ge Y/X$.
With $b=\sigma(ah)^{\sigma-1}$ we obtain
\[
  L_{\sigma,d} E_\sigma(U,1)\ge b A
       \big[1-\delta(7I+aC/\sigma)\big],
 \qquad I=\int_0^{1-ah}\frac{E^\nu}{1-E}\,dE.
\]
We verify that this exceeds $0.525$ and apply \eqref{ds:integral}.

For $0.9\le Y\le4$ use $a=1$. The bound for $J(\nu)$
in Theorem~\ref{ht:below} gives $I\le\log 2$,
since $J\ge1+\log(1/(2h))$ and the omitted tail
in $J$ is at most $1-h$.
Thus the lower bound is at least
\[
 \frac{19}{20}Y\left[1-\frac1{20}
       \left(7\log 2+\frac{120(1+6Y)}{361}\right)\right]>0.525 .
\]
The last inequality follows at both ends and then by concavity.
For $Y\ge4$ take $a=1/10$, so $I<2.051$ as proved there.
Now $b\ge1$ because $ah\le1/20$ and
$-\log\sigma\le\delta/\sigma$. For $4\le Y\le25$ use
\[
 Y\left[1-\frac1{20}
        \left(7\cdot2.051+\frac{12(1+6Y)}{361}\right)\right]>0.525 ,
\]
again by the two endpoints and concavity. Finally for $Y\ge25$
use $C=C_d$. The linear bound for $7I+aC_d/\sigma$
at the end of Theorem~\ref{ht:below} is at most
$7\cdot1.934+2\cdot57.3/19<19.57$,
so $Y(1-19.57/20)>0.525$.

\emph{The remaining range $X<9/2$.}
We use the cutoff and trapezoid argument of
\cite[Lemma~5.3]{Sums} with our volume estimate.
Keep $n$ equal to the number of eigenvalues below one.
At the auxiliary energy $P_n$ the estimate yields
\[
 \sum_{j=1}^n\lambda_j(U)
 \ge nP_n-\sum_j(P_n-\lambda_j(U))_+
 \ge P_n\left(\frac{nd}{d+2}+nh B(n)\right).
\]
The trapezoid inequality for the concave function $P_t$ on
$[0,n]$ gives $\sum_{j=1}^n P_j\le P_n(nd/(d+2)+1/2)$. Hence
\begin{equation}\label{ds:rank}
 G_1\ge \sum_{j=1}^n(\lambda_j(U)-P_j)
       \ge P_n\big(nh B(n)-1/2\big),\qquad
       P_n=(nh/X)^{2/d}.
\end{equation}
Both $P_n$ and $nB(n)$ increase in $n$.
For $d=2$ we have $M<9$. When $n\ge9$ this yields
\[
 G_1\ge\frac nM\,\frac{\sqrt{1+12n}-7}{12}
        >0.284>0.063 X .
\]
When $3\le n\le8$ use the table in the proof of
\cite[Lemma~5.5]{Sums}. Its lower bounds on
$R^2\sum_{j=1}^n\lambda_j(U)$ are respectively
$29.2,47.0,68.4,93.6,122.2,154.5$, each greater than
$2n(n+1)+n$. As $R^2=4M<36$ and $R^2\sum_{j=1}^n P_j=2n(n+1)$,
this gives $G_1>0.02 n$. Both cases follow by \eqref{ds:power}.

For $d\ge3$ we may assume $X<5/2$. Indeed for $5/2\le X<9/2$
we have
\[
 X B(M)\ge\frac{X}{1/2+\sqrt{1/4+(5/3)(5X/2)^{2/3}}}>0.8.
\]
Indeed both $(d+2)/d^2$ and $M^{2/d}$ decrease with $d$
here, the latter since $\log M>d/(d+2)$ for $M=(d+2)X/2$.
The quotient on the right increases with $X$.
Thus $G_1>0.3>0.063X$.

For $d\ge4$ use $n\ge d+1$, so $nh\ge5/3$ and
$P_n>\sqrt{2/3}$. Since $(d+1)^{2/d}\le\sqrt5$,
\[
 B(d+1)\ge\big(1/2+\sqrt{1/4+18\sqrt5/16}\big)^{-1}>0.46 .
\]
Hence \eqref{ds:rank} exceeds $0.16$.
For $d=3$ and $n\ge5$, use $P_n>(4/5)^{2/3}>0.8$ and
$B(5)>1/(1/2+\sqrt{1/4+5})>0.358$ by $5^{2/3}<3$.
This gives more than $0.8(2\cdot0.358-1/2)>0.16$.
Both cases suffice since $0.063X<0.16$.
For $d=3,n=4$, we have $P_4>(16/25)^{2/3}>0.74$
and $B(4)>0.382$ by $4^{2/3}<2.52$.
Thus \eqref{ds:rank} exceeds $0.74(1.6\cdot0.382-1/2)>0.08$.
Apply the first estimate of \eqref{ds:power}.

This proves strict comparison whenever some eigenvalue lies below one. The case $n=0$ was treated above. For orders above one integrate the order-one comparison
by Riesz iteration, observing strictness on a positive length
energy interval whenever $k^2>P_1$.
\end{proof}

\section{A lower count from the Dirichlet heat loss}\label{lc:section}

\begin{theorem}\label{lc:main}
For every open $U\subset\mathbb R^d$ of finite positive volume,
$d\ge1$ and $k>0$, let $N_U^<(k^2)$ count the Dirichlet
eigenvalues strictly below $k^2$. Then
\begin{equation}\label{lc:bound}
 L_{0,d}|U|k^d-N_U^<(k^2)
       \le 32 L_{0,d} k^d D_U\!\left(\frac{d+2}{12k^2}\right).
\end{equation}
\end{theorem}

We use the phase coordinates of \cite{Blanchi,Phase} for a lower
estimate. The auxiliary paths have two free ends. This removes the
endpoint cost even when the dimension of the transverse space tends
to infinity. A spatial factor in the trial map takes care of the
Dirichlet condition.

\subsection{A lower estimate with two free ends}
Let $F$ be a real positive definite symmetric $m\times m$ matrix,
$L(t)$ a continuous real symmetric matrix on $[0,b]$, $b>0$.
Write $n_-$ for the strict negative index on $H^1((0,b);\mathbb R^m)$
of the form
\[
              \int_0^b (|u'|^2-\langle u,L(t)u\rangle)\,dt .
\]
For a self-adjoint matrix $C$ let $C_-=(-C)_+$.

\begin{lemma}\label{lc:free}
With no sign assumption on $L$,
\[
 \pi n_-\ge\int_0^b
  \left(\operatorname{Tr} F-
  \operatorname{Tr}\left[F^{-1/2}(L(t)-F^2)F^{-1/2}\right]_-\right)dt .
\]
\end{lemma}
\begin{proof}
Use a real parameter $\lambda$ and solve
$u'=p$, $p'=-(L+\lambda I)u$ from arbitrary initial $u(0)$
and $p(0)=0$. On complexifying, the coordinates
\[
 z_\pm=F^{-1/2}p\pm iF^{1/2}u
\]
satisfy $z_+=\mathcal U(t,\lambda)z_-$ for a unitary matrix.
Indeed $\langle u,p\rangle$ remains real, hence the norms agree,
and $z_-=0$ forces both $u$ and $p$ to vanish.
At $t=0$ we have $\mathcal U=-I$. Write
$C=F^{-1/2}(L+\lambda I-F^2)F^{-1/2}$.
As $z_\pm'=\pm iFz_\pm+\tfrac i2 C(z_+-z_-)$, we get
\[
 -i\mathcal U^*\partial_t\mathcal U
   =\mathcal U^* F\mathcal U+F+
       \tfrac12(I-\mathcal U)^* C(I-\mathcal U).
\]
Choose the continuous argument of $\det\mathcal U$ starting at $m\pi$,
and let $\phi$ denote half that argument. Its derivative in $t$
is half the trace on the left, as for the generator in the proof of \cite[Proposition~2.3]{Phase}. Thus
$\partial_t\phi\ge\operatorname{Tr} F-\operatorname{Tr} C_-$,
since $\|I-\mathcal U\|\le 2$.

To evaluate the turns, keep $b$ fixed and vary $\lambda$.
For $\lambda$ sufficiently negative, $L+\lambda I<0$ throughout.
For $t>0$ the terminal data are then a graph $p=K u$ with
$K$ symmetric positive definite, by integration by parts
and polarization. Its eigenangles in the unitary coordinates lie
in $(0,\pi)$, since the corresponding eigenvalues are
$(r+i)/(r-i)$ for $r$ in the spectrum of $F^{-1/2}K F^{-1/2}$.
Thus $\phi(b,\lambda)$ is half the sum of principal arguments in
$(-\pi,\pi)$, by continuity from $t=0$.

At the fixed right endpoint the eigenangles increase through
every crossing of $-1$ as $\lambda$ increases. In fact, with a
dot denoting differentiation in $\lambda$ at fixed initial data,
\[
 \begin{aligned}
 z_-(b)^*(-i\mathcal U^*\partial_\lambda\mathcal U)(b,\lambda)z_-(b)
 &=2(p^*\dot u-u^*\dot p)(b)
   =2\int_0^b |u|^2\,dt .
 \end{aligned}
\]
The first identity follows by differentiating $z_+=\mathcal U z_-$
and the second by the equation. The generator is therefore positive
definite. At a multiple crossing its compression gives the first
derivatives of the angles, by taking a local Hermitian logarithm
and differentiating on the eigenspace. The matrices are analytic
in $\lambda$ by iteration of the integral equation.
A crossing of $-1$ means $p(b)=0$, so its multiplicity is the
Neumann eigenvalue multiplicity. Each such crossing increases
the difference between $\phi(b,\lambda)$ and half the sum of
principal arguments by $\pi$ per eigenvalue.
Thus at negative $\lambda$ off the spectrum,
$\phi(b,\lambda)\le m\pi/2+\pi n_-$.
Let $\lambda$ increase to zero from below. Since
$\phi(0,\lambda)=m\pi/2$, integration in $t$ proves the lemma,
also when zero is an eigenvalue.
\end{proof}

\subsection{The Dirichlet trial}
\begin{proof}[Proof of Theorem~\ref{lc:main}]
By dilation take $k=1$. Fix a real $v\in C_c^\infty(U)$, extended
by zero, and put $c=\pi/2$, $w=\sin(cv)$ and $W=w^2$.
Use one axial coordinate $t$ and $n=d-1$ transverse coordinates
$y$. By translation take the support in $0<t<b$. For
$0<\epsilon<1$ let $\Omega=\{p\in\mathbb R^n:1-|p|^2>\epsilon\}$,
let $F$ multiply by $f(p)=\sqrt{1-|p|^2}$ on $L^2(\Omega)$,
and let $J$ be the isometry given by extension by zero followed by the unitary
inverse Fourier transform. For $n=0$ use a single point of mass one
and $F=J=I$. Real coordinates in frequency correspond to the
fixed space of $g(p)\mapsto\overline{g(-p)}$.
Define, at each $t$,
\[
 T=J^* W J,\quad Q=c^2J^*|\nabla v|^2 J,\quad
 L=\operatorname{Re}(F^2 T)-Q,\qquad
 \operatorname{Re}B=(B+B^*)/2 .
\]
Here $0\le T\le I$ and $T,Q$ are positive trace class,
continuous in trace norm, by the Hilbert--Schmidt kernels of
$wJ$ and $(\nabla v)J$.

For any finite-dimensional real transverse space of such frequencies
and every $H^1$ path $u$ in it, take $w Ju$ as trial function in
$H^1_0(U)$. Its support is compact in $U$ regardless of the two
endpoint values of $u$. The axial derivative satisfies
\[
 |\partial_t(w Ju)|^2
 \le |Ju'|^2+c^2|\partial_t v|^2|Ju|^2
\]
by the sine and cosine identity. Transverse integration by parts gives
\[
 \int_{\mathbb R^n} (|w Ju|^2-|\nabla_y(w Ju)|^2)\,dy
 =\operatorname{Re}\langle Ju,WJ F^2 u\rangle
                      -\int_{\mathbb R^n}|\nabla_y w|^2|Ju|^2\,dy .
\]
Thus the Dirichlet form minus the squared norm on the trial is
at most $\int_0^b (|u'|^2-\langle u,L u\rangle)\,dt$.
A strictly negative space for the latter maps injectively into
one for the former.

\paragraph{Cancellation in finite dimension.}
Let $P$ be a finite-rank orthogonal projection preserving the
real structure and use subscripts $P$ for compression. Set
\[
 K=\tfrac12[F,[F,T]],\qquad
 L=FTF+K-Q,\qquad E_P=(FTF)_P-F_P T_P F_P .
\]
Use Lemma~\ref{lc:free} with $F_P,L_P$. Since $0\le T_P\le I$,
\[
 \begin{aligned}
 F_P^{-1/2}(L_P-F_P^2)F_P^{-1/2}
 &= -F_P^{1/2}(I-T_P)F_P^{1/2}
       +F_P^{-1/2}(K_P+E_P-Q_P)F_P^{-1/2}.
 \end{aligned}
\]
The trace of the negative part is subadditive by its variational
formula. The first term therefore leaves precisely
$\operatorname{Tr}F_P T_P$ in the lower bound after subtracting
its cost from $\operatorname{Tr}F_P$.

Take increasing such projections tending strongly to the identity,
using a real orthonormal basis. At fixed $\epsilon$ the compressed
inverse square roots extended by zero converge strongly to $F^{-1/2}$
and are uniformly bounded by $\epsilon^{-1/4}$, by continuous
functional calculus on $\{0\}\cup[\sqrt\epsilon,1]$.
We have $\|E_P\|_1\to0$ in trace norm since both terms converge
in trace norm to $FTF$, by finite-rank approximation of $T$.
The same convergence applies to the remaining products, and the
trace of the negative part is Lipschitz in trace norm. All terms
after cancellation are dominated by a constant depending on
$\epsilon$ times $\operatorname{Tr}(T+Q)$, integrable in $t$.
Thus
\begin{equation}\label{lc:raw}
 \pi N_U^<(1)\ge\int_0^b
   \left(\operatorname{Tr} FT-\operatorname{Tr} F^{-1}Q
            -\tfrac12\|F^{-1/2}K F^{-1/2}\|_1\right)dt.
\end{equation}
Here the last factor $1/2$ follows from
$\operatorname{Tr}F^{-1}K=0$ by cyclicity, so both parts have
equal trace.

\paragraph{The transverse commutator.}
For $n\ge1$ put $d\mu(p)=dp/(2\pi)^n$ and
\[
 B_j(r)=\int_\Omega f(p)^{2j-1} e^{-2rf(p)}\,d\mu(p),
                     \qquad j=0,1.
\]
The Fourier kernel of $F^{-1/2}K F^{-1/2}$ has the factor
$(f(p)-f(q))^2/(2\sqrt{f(p)f(q)})$ multiplying the kernel of $T$.
Write
\[
 (f(p)-f(q))^2=(f(p)^2-f(q)^2)
     \int_0^\infty (f(p)-f(q))e^{-r(f(p)+f(q))}\,dr .
\]
In the Fourier integral of $W$ the first difference amounts to
replacing $W(y)$ by $i(p+q)\cdot\nabla_y W(y)$ since
$i(p+q)\cdot i(p-q)=|q|^2-|p|^2$.
For each $y,r$, splitting both $p+q$ and $f(p)-f(q)$ gives four
rank-one kernels, each of trace norm before the factor $1/2$
at most $|\nabla_y W(y)|\sqrt{B_0(r)B_1(r)/n}$.
Indeed the two factors have weights $f^{1/2}e^{-rf}$ and
$f^{-1/2}e^{-rf}$ respectively, and a scalar product with
$p$ or $q$ on either side costs at most $1/\sqrt n$ times
the vector length by rotational symmetry and $|p|\le1$.
All integrals here converge absolutely in trace norm at fixed
$\epsilon$, by exponential decay. Hence
\[
 \tfrac12\|F^{-1/2}K F^{-1/2}\|_1
 \le \frac{\|\nabla_y W\|_{L^1}}{\sqrt n}
                 \int_0^\infty\sqrt{B_0(r)B_1(r)}\,dr .
\]
Cauchy--Schwarz with weights $r^{-1/2},r^{1/2}$, followed by
integration in $r$ and enlargement to the full unit ball, gives
\[
 \begin{aligned}
 \int_0^\infty\sqrt{B_0 B_1}\,dr
 &\le\frac{\sqrt\pi}{2\sqrt2}
                 \sqrt{L_{-3/4,n}L_{-1/4,n}}
 \le\frac34 L_{-1/2,n}.
 \end{aligned}
\]
Indeed for $\alpha>-1$ the integral of $f^{2\alpha}$ on the unit
ball with measure $d\mu$ equals $L_{\alpha,n}$ by the beta
integral. Gamma log convexity bounds the ratio of the geometric
mean to $L_{-1/2,n}$ by
$\sqrt{\Gamma(1/4)\Gamma(3/4)}/\Gamma(1/2)=2^{1/4}$,
and $\sqrt\pi/2^{5/4}<3/4$.

\paragraph{The constant.}
The traces of $FT$ and $F^{-1}Q$ are the corresponding spatial
integrals of $W$ and $c^2|\nabla v|^2$ times the integrals of
$f$ and $1/f$ over $\Omega$ with measure $d\mu$, respectively,
by the squared Hilbert--Schmidt norms. Send $\epsilon$ to zero
in their coefficients in \eqref{lc:raw}. Since
$L_{1/2,n}=\pi L_{0,d}$ and $L_{-1/2,n}=d L_{1/2,n}$, we get
\[
 |U|-\frac{N_U^<(1)}{L_{0,d}}
 \le \int_U(1-W)+d c^2\int_U|\nabla v|^2+
            \frac{3d}{4\sqrt n}\int_U|\nabla_y W|.
\]
For $d=1$ omit the last term throughout, as $K=0$.
Let $s=(d+2)/12$, $X=\|1-v\|_{L^2(U)}$ and
$Y=\sqrt s\|\nabla v\|_{L^2(U)}$. Since
$|\cos(cv)|\le c|1-v|$, we have
$1-W\le c^2|1-v|^2$ and
$|\nabla_y W|\le 2c^2|1-v|\,|\nabla v|$.
Use $d/s\le12$ and $d/\sqrt{ns}\le\sqrt{12}$ for $d\ge2$.
The last bound for the deficit is at most
\[
 c^2(X^2+12Y^2+3\sqrt3\,XY)\le 32(X^2+Y^2),
\]
as $X^2+12Y^2+3\sqrt3\,XY\le (51/4)(X^2+Y^2)$.
Take the infimum over $v$ by density to finish the proof.
\end{proof}

\subsection{The signed deficits at all orders}

Recall $E_0(U,k)=d_U(k^2)/(L_{0,d}k^d)$, with the closed count.

\begin{corollary}\label{lc:all}
For every open $U\subset\mathbb R^d$ of finite positive volume, $d\ge1$, $k>0$
and $\sigma\ge0$, set $s_\sigma=(d+2\sigma)/(12k^2)$. Then
\[
       -616 D_U(s_\sigma)\le E_\sigma(U,k)\le 32 D_U(s_\sigma).
\]
\end{corollary}
\begin{proof}
For $\sigma\ge1$ use Theorem~\ref{ht:comparison}. Take
$0\le\sigma<1$. If $\sigma>0$ use the beta integral to write
\[
 E_\sigma(U,k)=\mathbb E\,E_0(U,k\sqrt Z),\qquad
                Z\sim\operatorname{Beta}(d/2+1,\sigma).
\]
For $\sigma=0$ take $Z=1$. In either case
$\mathbb E(1/Z)=(d+2\sigma)/d$.

To prove the upper bound, keep the same compact test $v$ at all
frequencies. Choose its axial direction so that
$\|\nabla_y v\|_2^2\le (d-1)\|\nabla v\|_2^2/d$ by averaging over
the coordinate axes. At frequency $k\sqrt Z$ the gradient square
and variation terms in the bound following \eqref{lc:raw}
acquire factors $1/(k^2 Z)$ and $1/(k\sqrt Z)$ by dilation.
The bound for the strict count applies to the closed count as well.
Taking expectations and using
$\mathbb E Z^{-1/2}\le\sqrt{\mathbb E Z^{-1}}$ gives
\[
 E_\sigma(U,k)\le c^2\left(
 X^2+\frac{d+2\sigma}{k^2}\|\nabla v\|_2^2
             +\frac{3\sqrt{d+2\sigma}}{2k}X\|\nabla v\|_2\right)
\]
with $c=\pi/2$ and $X=\|1-v\|_{L^2(U)}$. The last term is
unnecessary in dimension one. Use the preceding quadratic
estimate with $Y=\sqrt{s_\sigma}\|\nabla v\|_2$ and take the
infimum.

For the other direction the interval count suffices in dimension
one. In $d\ge2$ Lemma~\ref{un:count} applied to $kU$ at energy
$Z$ gives $E_0(U,k\sqrt Z)\ge-C_d Z^{-1/2} E_1(U,k)$.
Use $E_1(U,k)\le 7D_U(s_1)$ and
$D_U(s_1)\le(s_1/s_\sigma)D_U(s_\sigma)$ from the variational
formula. The resulting factor is bounded by
\[
  7C_d\,\frac{d+2}{\sqrt{d(d+2\sigma)}}
       \le 7\left(12\frac{d+2}{d}
                       +32\sqrt{\frac{2(d+2)}d}\right)\le616 .
\]
\end{proof}

\section{Individual ranks and simultaneous estimates at all orders}\label{rk:section}

The comparison with the heat loss also gives information at order
zero. In this section $d\ge2$, $\nu=d/2$ and $P_x$ denotes the
Weyl prediction from Section~\ref{ds:section}. Recall that
\cite[Corollary~1.6]{Sums} gives a surface-order improvement
for infinitely many individual Dirichlet eigenvalues.

\begin{theorem}\label{br:main}
For every open $U$ of finite positive volume in dimension $d\ge2$
and every real $N\ge 2^{24}$ put
\[
            P_x=\left(\frac{x}{L_{0,d}|U|}\right)^{2/d}\quad(x\ge0),\qquad
            \eta=\frac{D_U((d+2)/(12P_{16N}))}{64|U|}.
\]
Then $\eta\ge N^{-1/d}/640$.
There is a family of disjoint blocks of consecutive integers in
$[N,16N]$, each containing at least $N\eta/2$ integers,
with at least
\[
                   N/3200
\]
integers altogether, having the following properties.
For every integer $j$ in these blocks,
\[
                       \lambda_j(U)>P_{j(1+\eta)} .
\]
At every $E\in[P_j,P_{j(1+\eta)}]$ simultaneously
\begin{equation}\label{br:all}
    E_\sigma(U,\sqrt E)\ge \tfrac1{17} E_1(U,\sqrt E)>0
                        \qquad(\sigma\ge0),
\end{equation}
and the Dirichlet Riesz sum $\sum_j(E-\lambda_j)_+^\sigma$ is strictly smaller than the discrete
Weyl sum $\sum_{j\ge1}(E-P_j)_+^\sigma$ for every $\sigma\ge0$.
At order zero use the closed counts for both sequences.
\end{theorem}

\begin{proof}
Write $V=|U|$, $s_x=(d+2)/(12P_x)$, $z_x=D_U(s_x)/V$.
For $x\ge1$ the ball comparison \eqref{ds:volume} and the
gamma estimate of Section~\ref{ds:section} give
\begin{equation}\label{br:z}
 z_x\ge \frac{d}{\nu+\sqrt{\nu^2+3(d+2)x^{2/d}}}
                  \ge\tfrac25 x^{-1/d},
\end{equation}
since $3(d+2)/d^2\le3$. For $N\le x\le16N$ we thus have
$z_x\ge z_{16N}=64\eta\ge N^{-1/d}/10$ by monotonicity. Set
\[
 H(E)=\int_0^E d_U(t)\,dt=L_{1,d}E^{\nu+1} E_1(U,\sqrt E).
\]
Theorem~\ref{ht:comparison} used at the two cutoffs with
$r=(d+2)/(12E)$ yields
\begin{equation}\label{br:ratio}
 H(t)\le(6+t/E)(t/E)^\nu H(E)\le7(t/E)^\nu H(E)
                    \qquad(0<t\le E).
\end{equation}

\emph{Record energies.}
Let $\beta=(\nu+1)/8$,
$f(x)=\log(H(P_x)/P_x^\beta)$ and $m(x)=\max_{0<y\le x} f(y)$.
The maximum exists since $f(y)\to-\infty$ at zero.
Both functions are locally Lipschitz on $(0,\infty)$.
On the interval $[9N/8,16N]$ the running maximum increases by
at least
\[
 \frac{\nu-\beta}{\nu}\log(128/9)-\log 7
      \ge \tfrac34\log(128/9)-\log7>1/25 ,
\]
by \eqref{br:ratio} applied to every $y\le9N/8$ at $E=P_{16N}$.
The last comparison follows from $(128/9)^3>(7\cdot25/24)^4$.

Let $B$ be the set of $x\in(9N/8,16N)$ where $P_x$ is not an
eigenvalue, both derivatives exist and $m'(x)>0$. There $m=f$
and $m'=f'$, since $m$ is locally constant where $m>f$.
Use Theorem~\ref{lc:main} and $H(P_x)\ge xP_x z_x/(\nu+1)$ to get
\[
 xf'(x)=\frac{P_x d_U(P_x)}{\nu H(P_x)}-\frac\beta\nu
   \le 32\,\frac{\nu+1}{\nu}\le64.
\]
Since $m$ is nondecreasing, integration gives
\begin{equation}\label{br:mass}
   \int_B \frac{dx}{x}\ge\frac1{1600}.
\end{equation}

At such an $x$, put $E=P_x$. Then
$d_U(E)\ge\beta H(E)/E$ and $H(t)\le(t/E)^\beta H(E)$
for $0<t<E$. Thus $E_0(U,\sqrt E)\ge E_1(U,\sqrt E)/8$.
For $0<\sigma<1$, integrate the derivative of
$H(t)-(t/E)^\beta H(E)$ against $\sigma(E-t)^{\sigma-1}$.
Integration by parts gives a nonnegative integral since the
difference is nonpositive, vanishes at the endpoints and is
$O(E-t)$ at the upper one. By the beta integral,
\[
 E_\sigma(U,\sqrt E)\ge
       \frac{\Gamma(1+\beta)\Gamma(\nu+1+\sigma)}
            {\Gamma(\beta+\sigma)\Gamma(\nu+2)} E_1(U,\sqrt E)
       \ge \tfrac18 E_1(U,\sqrt E).
\]
The ratio is increasing by log convexity and has value $1/8$
at zero. For $\sigma\ge1$, Theorem~\ref{ht:comparison}
and monotonicity of the loss give a factor $1/7$ at all energies.

\emph{Persistence to the left.}
For $x\in B$ and $(1-2\eta)x\le y\le x$ put $r=P_y/P_x$.
By monotonicity of the unnormalized sums, for $0\le\sigma\le1$
\[
 r^{\nu+\sigma} E_\sigma(U,\sqrt{P_y})
 \ge E_\sigma(U,\sqrt{P_x})-V(1-r^{\nu+\sigma})
 \ge \tfrac1{16} E_1(U,\sqrt{P_x}).
\]
Indeed $1-r^{\nu+\sigma}\le1-(y/x)^2\le4\eta\le z_x/16$.
By the record property $H(P_y)\le H(P_x)$. As
$r\ge1-2\eta\ge31/32$,
division gives the factor $r^{1-\sigma}/16\ge1/17$ in
\eqref{br:all} at $P_y$.

Each integer $j\in[(1-2\eta)x,(1-\eta)x]$ belongs to $[N,16N]$
since $(1-2\eta)9/8>1$.
It satisfies $j(1+\eta)\le x$ and
$j>N_U(P_x)$ since $x-N_U(P_x)\ge xz_x/8$. This proves the
rank bound and \eqref{br:all} on the stated energy interval.
The union of these real intervals of indices over $x\in B$
has components of length at least $N\eta\ge 2$.
It contains $(1-\eta)B$ and lies in $[N,16N]$.
Each component contributes at least half its length in integers.
As $|B|\ge(9N/8)\int_B dx/x$, \eqref{br:mass} gives at least
$(1-\eta)9N/(16\cdot1600)>N/3200$ integers in total.

\emph{Discrete comparison.}
Write $E=P_y$ with $y\ge N$ as above. For $0\le\sigma\le1$,
the integral of the Weyl summand over real indices minus its
sum over positive integers is at most $E^\sigma$ by monotonicity,
also with the closed count at zero. By \eqref{br:all}, the unnormalized
deficit $L_{\sigma,d}E^{\nu+\sigma}E_\sigma(U,\sqrt E)$ is at least
$E^\sigma y z_y/(17(\nu+1))$, since $L_{\sigma,d}\ge L_{1,d}$.
If $\nu\le5\log y$ this exceeds $E^\sigma$, by
$\tfrac25\sqrt y>17(1+5\log y)$ for $y\ge2^{24}$.
In the other case $\nu>5\log y>32$. By Faber--Krahn and the
ball bound $R^2\lambda_1(B_R)\ge\nu^2$ (integrate the divergence
of $x|u|^2$ and apply Cauchy--Schwarz), Stirling's upper bound gives
\[
 \frac{\lambda_1(U)}{P_1}\ge
      \frac{\nu^2}{4\Gamma(\nu+1)^{2/\nu}}
      \ge\frac{e^2}{4}(2\pi\nu)^{-1/\nu}
              \exp(-1/(6\nu^2))>e^{1/5}>y^{1/\nu}.
\]
Thus no Dirichlet mode occurs and the Weyl sum is positive.
For orders above one use Theorem~\ref{ds:main}.
\end{proof}

\clearpage
\phantomsection\addcontentsline{toc}{section}{Part A. Perimeter, cracks and capacity}
{\centering\Large\bfseries Part A. Perimeter, cracks and capacity\par}\bigskip
\setcounter{section}{0}\setcounter{theorem}{0}\setcounter{equation}{0}
\renewcommand{\thesection}{A\arabic{section}}\renewcommand{\theHsection}{A\arabic{section}}

\section{The boundary term and its equality cases}

In Part~A we use energy $E$ in place of frequency $k=\sqrt E$.
The normalized deficit $F_\sigma$, defined below, satisfies $F_\sigma(U,E)=E_\sigma(U,\sqrt E)$ for all $\sigma\ge0$.
We keep $D_U$ for the expected loss of heat content.
In Theorem~\ref{K:surf:fixed} and Corollary~\ref{K:surf:fixedranks}, $P$ denotes perimeter.
In Sections~A2 and A3, $E_i$ is an approximating set and $P_i$ its perimeter.
In Section~\ref{K:surf:ranks}, $P_x$ again denotes the Weyl prediction at rank $x$.

On a bounded Lipschitz domain the Riesz means of the Dirichlet eigenvalues of every positive order have
two-term asymptotics. The first term is proportional to the volume and the second, which is subtracted, to the
surface area of the boundary \cite[Theorem~1.1]{KFL}. We ask when the same second term is correct on an
open set of finite volume and finite perimeter, without any regularity of its boundary. The perimeter does
not see a crack. If we remove a closed flat disk of codimension one from the interior of a set, then
neither the volume nor the perimeter changes, but the perimeter no longer gives the correct boundary term. We prove that the perimeter always gives a
sharp lower bound for the boundary correction, and that this bound is attained in the limit if and only if the interior cracks
have negligible capacity (Theorem~\ref{K:surf:fixed}). Here the interior cracks at scale $h$ are the part of the
complement where the average of the indicator of the set over a centered Gaussian of width $h$ exceeds one half by a fixed amount. This can
capture more than literal cracks, for example small holes and narrow inward cusps.

Let $d\ge2$. For an open set $U\subset\mathbb R^d$ of finite
positive volume, let $A_U$ be its Dirichlet Laplacian. Its spectrum is discrete, also when $U$ is unbounded,
because $H^1_0(U)$ embeds compactly into $L^2(U)$, see Section~1. Let
$\lambda_j(U)$, $j\ge1$, be its eigenvalues in nondecreasing order, repeated according to
multiplicity. Write $Q_U(t)=e^{-tA_U}$. Define
\begin{align*}
 J_U(t)&=|U|-(4\pi t)^{d/2}\operatorname{Tr} Q_U(t),\\
 B_U(t)&=|U|-\langle\mathbf1,Q_U(t)\mathbf1\rangle,\\
 D_U(t)&=|U|-\langle\mathbf1,(I+tA_U)^{-1}\mathbf1\rangle
             =\int_0^\infty e^{-u}B_U(tu)\,du .
\end{align*}
Thus $B_U$ measures heat lost through the Dirichlet boundary and
$D_U$ averages this loss at an exponential time. We use the
variational formula
\[
 D_U(t)=\min_{v\in H^1_0(U)}
             \int_U \left(|1-v|^2+t|\nabla v|^2\right).
\]
The Euler equation gives the minimizer $(I+tA_U)^{-1}\mathbf1$.
For compact $K\subset\mathbb R^d$ and $h>0$, write
\[
 \operatorname{cap}_h(K)=\inf\left\{
    \int_{\mathbb R^d} (|v|^2+h^2|\nabla v|^2):
    v\in H^1(\mathbb R^d),\
    v\ge1\ \text{a.e.\ in a neighborhood of }K\right\}.
\]
Let $G_h$ be the centered Gaussian density with covariance $h^2 I$.

For an energy $E>0$ and an order $\sigma\ge0$ define the normalized spectral deficit
\[
 F_\sigma(U,E)=|U|-\frac{R_\sigma(U,E)}{L_{\sigma,d}E^{d/2+\sigma}},
 \qquad L_{\sigma,d}=\frac{\Gamma(1+\sigma)}
 {(4\pi)^{d/2}\Gamma(1+d/2+\sigma)} .
\]
Here $R_\sigma(U,E)=\sum_j(E-\lambda_j(U))_+^\sigma$ is the Riesz mean of order $\sigma$ for
$\sigma>0$, while $R_0(U,E)$ counts eigenvalues through $E$,
including equality. Put $a_\sigma=L_{\sigma,d-1}/(4L_{\sigma,d})$.
Write $U^c=\mathbb R^d\setminus U$. The sets whose capacity we take below are compact, since Gaussian
averages of finite-volume indicators are continuous and vanish
at infinity.

\begin{theorem}\label{K:surf:fixed}
Let $d\ge2$ and let $U\subset\mathbb R^d$ be an open set of finite positive volume and finite distributional perimeter
$P=|D\mathbf1_U|(\mathbb R^d)$, where $D\mathbf1_U$ is the distributional gradient of the indicator. Then
\begin{align*}
 \liminf_{h\downarrow0}\frac{J_U(h^2)}h&\ge \frac{\sqrt\pi}2 P,
 &\liminf_{h\downarrow0}\frac{B_U(h^2)}h&\ge\frac2{\sqrt\pi}P,\\
 \liminf_{h\downarrow0}\frac{D_U(h^2)}h&\ge P,
 &\liminf_{h\downarrow0}\frac{F_\sigma(U,h^{-2})}h&\ge a_\sigma P
                      \quad(\sigma>0).
\end{align*}
For each of these four quantities, and for each $\sigma>0$ in the last one, the limit exists and is equal to the displayed
bound if and only if, for every fixed $0<\tau<1/2$,
\begin{equation}\label{K:surf:capacity}
 \operatorname{cap}_h
 \big(U^c\cap\{G_h*\mathbf1_U\ge1/2+\tau\}\big)=o(h).
\end{equation}
In particular, if the limit is equal to the bound for a single positive
Riesz order, then this holds for all positive orders and for the three heat quantities.
\end{theorem}

No regularity of the topological boundary is required. For instance,
convex sets satisfy \eqref{K:surf:capacity} by separation. Removing a
closed interior flat disk of codimension one leaves the Gaussian average $G_h*\mathbf1_U$
and the perimeter unchanged but violates the capacity condition.
The Gaussian average tends uniformly to one on the disk, whose capacity $\operatorname{cap}_h$
is at least $2h$ times its area. Indeed on a normal half-line the
integral of $v^2+h^2|v'|^2$ dominates $h|v(0)|^2$ by completing
the square. Apply this on both sides and integrate over the disk.

\subsection{Moving domains}

For any measurable set $U$ of finite volume define
\[
 T_U(r)=\frac1{r\beta_d}\int_{|z|<1}|U\triangle(U+rz)|\,dz,\qquad
 \beta_d=\int_{|z|<1}|z_1|\,dz .
\]
We call $T_U(r)$ the averaged translation quotient and use it as a measure of boundary size at scale $r$.
It is positive for $r>0$ and $|U|>0$, since a nonzero integrable
indicator has no nonzero period.

\begin{theorem}\label{K:surf:moving}
Let $d\ge2$, let $U_i\subset\mathbb R^d$, $i\ge1$, be open sets of finite positive volume and let
$M_i=T_{U_i}(1)$. Assume
\begin{equation}\label{K:surf:flat}
                 T_{U_i}(r)/M_i\to1\qquad\text{for each }r>0 .
\end{equation}
For each $t>0$ the lower limit, as $i\to\infty$, of each of the following
expressions is at least one.
\begin{equation}\label{K:surf:three}
 \frac{2J_{U_i}(t)}{\sqrt{\pi t}\,M_i},\qquad
 \frac{\sqrt\pi\,B_{U_i}(t)}{2\sqrt t\,M_i},\qquad
 \frac{D_{U_i}(t)}{\sqrt t\,M_i}.
\end{equation}
For $\sigma>0$, $E>0$ we also have
\[
              \liminf_{i\to\infty}
               \frac{\sqrt E\,F_\sigma(U_i,E)}{M_i}\ge a_\sigma .
\]
The following conditions are equivalent.
\begin{enumerate}
 \item For all $0<\tau<1/2$,
 $\operatorname{cap}_1(U_i^c\cap
           \{G_1*\mathbf1_{U_i}\ge1/2+\tau\})=o(M_i)$.
 \item At least one expression in \eqref{K:surf:three} tends to one at
 some fixed $t>0$.
 \item All three converge to one for every $t>0$.
 \item For some fixed $\sigma>0$ and some fixed $E>0$ we have
 $\sqrt E\,F_\sigma(U_i,E)/M_i\to a_\sigma$.
 \item The limit in (4) holds for all $\sigma>0$ and $E>0$.
\end{enumerate}
More precisely, at fixed $t,E,\sigma>0$ and $0<\tau<1/2$, each of the
differences
\[
 J_{U_i}(t)-\frac{\sqrt{\pi t}}2M_i,\quad
 B_{U_i}(t)-\frac{2\sqrt t}{\sqrt\pi}M_i,\quad
 D_{U_i}(t)-\sqrt t\,M_i,\quad
 F_\sigma(U_i,E)-\frac{a_\sigma M_i}{\sqrt E}
\]
is bounded below by
\[
 c\,\operatorname{cap}_1(U_i^c\cap\{G_1*\mathbf1_{U_i}
                         \ge1/2+\tau\})-o(M_i)
\]
with $c>0$ depending only on these parameters and dimension.
\end{theorem}

To see how Theorem~\ref{K:surf:fixed} follows, take $U_i=h_i^{-1}U$
along any sequence $h_i\downarrow0$. For finite perimeter
$T_U(r)\to P$ as $r\downarrow0$. Indeed in each direction the
difference quotient converges to the directional variation, by
testing against smooth functions for the lower bound and mollifying
the segment inequality for the upper bound. Average by dominated
convergence, using $\int_{|z|<1}|z\cdot n|\,dz=\beta_d$ for unit $n$.
Thus $M_i\sim h_i^{1-d}P$. The three heat quantities scale by
$h_i^{-d}$ with time replaced by $h_i^2 t$, and $F_\sigma$ by
the same factor with energy replaced by $E/h_i^2$. The capacity
scales by $h_i^{-d}$ with parameter $h_i$. These substitutions
give the asserted implications, since a limit as $h\downarrow0$
at one fixed Riesz order applies also with $h_i/\sqrt E$ in place
of $h_i$ for each fixed $E>0$.

Section~\ref{K:surf:ranks} gives a consequence for individual eigenvalues, which does not need the capacity condition. For every fixed open set of finite
positive volume and finite perimeter, all fixed $b>1$ and $0<\epsilon<1/2$ and all large $N$, a positive
fraction of the ranks $j$ in $[N,bN]$ have an eigenvalue above the prediction of Weyl's law for the larger rank that is obtained
from $j$ by adding $1-\epsilon$ times the predicted perimeter correction to the count (Corollary~\ref{K:surf:fixedranks}).

\subsection{Background and method}

On bounded Lipschitz domains the two-term expansion for every
positive order is due to Frank and Larson \cite[Theorem~1.1]{KFL}. Together with
Theorem~\ref{K:surf:fixed} it shows that every nonempty bounded open set with Lipschitz boundary satisfies \eqref{K:surf:capacity}.
For arbitrary open sets, \cite[Theorem~1.3]{Sums} gives one
quarter of the expected Dirichlet correction for orders at
least one. The lower semicontinuity theorem in \cite[Theorems~1.2
and 1.4]{Shapes} yields the full coefficient at orders at least
$3/2$ and a possibly smaller positive one from order one.
That theorem allows all sequences of open sets of bounded volume that converge locally in measure, at energies tending to infinity. For the count itself on a fixed set of finite perimeter, \cite[Theorem~A4.1]{Phase} gives
a positive dimensional multiple of the perimeter correction at all high frequencies. Here we obtain the sharp coefficient at
every positive order and characterize equality. The
geometric hypothesis \eqref{K:surf:flat} imposes control at the
wavelength scale. We neither compute the smallest possible boundary term for
arbitrary varying domains nor deduce a pointwise two-term law
for the counting function.

The argument has three steps. First, near constancy of a
translation quotient forces almost every unit-scale boundary
profile, measured using an approximating perimeter, to look
like a half-space. A single Gaussian level set then gives a
comparison for Brownian paths and bridges. Second, a
bound on $|F_0|$ from Corollary~\ref{lc:all} permits passage from heat
trace to all positive orders. For a fixed set, Frank and Larson \cite[Theorem~6.1]{KFL} deduce
two-term asymptotics of Riesz means from those of the heat trace, for orders at least two and, given a remainder estimate at one
lower order, for all orders above that one. We need the passage for sequences of sets.
 Finally, at unit energy, a compact obstacle satisfying the interior half-ball condition of
Proposition~\ref{K:surf:obstacle} lowers each positive-order Riesz sum by at least a positive multiple of its capacity. We prove this by projecting
low modes of a slightly larger set onto modes of the original
domain. The comparison also gives the individual eigenvalue
estimates in Section~\ref{K:surf:ranks}.

\section{Translation quotients and smoothed profiles}

Assume \eqref{K:surf:flat} and usually suppress the index $i$.
Write $M=M_i$, $V=|U_i|$. Use $T_f$ also for integrable
functions with the $L^1$ difference in place of the symmetric
difference. For $t,r>0$,
\begin{equation}\label{K:surf:step}
 \sup_{|z|\le t}\|f(\cdot+z)-f\|_1\le C_d(r+t)T_f(r),\qquad
 |T_f(t)-T_g(t)|\le C_d t^{-1}\|f-g\|_1 .
\end{equation}
For $|z|\le r/2$ average the triangle inequality over the two
steps $y,z-y$ with $|y|<r/2$. Subdivision gives the rest of
the first estimate. The second follows by the triangle inequality.
Also $T_f(t)\le |Df|(\mathbb R^d)$ by integration along segments
and mollification. Since $T_U(t)\le C_d V/t$ and $t$ can be
arbitrarily large in \eqref{K:surf:flat}, $M=o(V)$. Some shift of
length at most $C_d V^{1/d}$ has symmetric difference at least
$V$, by averaging the overlap on a ball of volume $2V$. Thus
$V\le C_d(1+V^{1/d})M$ by \eqref{K:surf:step} and both $V,M$
tend to infinity.

Choose $r=r_i\downarrow0$ sufficiently slowly that $T_U(r)\sim M$.
Convolve $\mathbf1_U$ with a smooth probability kernel scaled
to a ball of radius $l=\sqrt r$, obtaining $v$. We have
\[
 \|v-\mathbf1_U\|_1\le C_d l M,\qquad
 \|\nabla^2 v\|_1\le C_d M/l,\qquad
 \|\nabla v\|_1\le T_v(r)+C_d r\|\nabla^2v\|_1\le(1+o(1))M .
\]
Use \eqref{K:surf:step}, subtracting the constant translate for
each second derivative of the kernel. For the last bounds
use Taylor expansion with integral remainder in the translation
quotient, then convolution contraction. Coarea supplies a level
between $\sqrt l$ and $1-\sqrt l$ with superlevel $E_i$ satisfying
\[
       |E_i\triangle U_i|=o(M_i),\qquad P_i=P(E_i)\sim M_i .
\]
Indeed coarea gives the upper bound $(1+o(1))M_i$ on perimeter,
and the discrepancy is bounded by $l^{-1/2}\|v-\mathbf1_U\|_1$.
Use $P_i\ge T_{E_i}(1)$ and \eqref{K:surf:step} for the lower bound.
In particular $T_{E_i}(t)\sim P_i$ at every fixed $t>0$.

Put $u=\mathbf1_{E_i}$, $Du=n\mu$ with $\mu=|Du|$ and $|n|=1$
$\mu$-almost everywhere. Here $n$ points inward. Let
$f_b=G_b*u$, $f=f_1$, $g=G_1*\mathbf1_U$, and $G=G_1$.
Let $\phi,\Phi$ denote the standard Gaussian density and
distribution function on the line. For each fixed $b>0$,
\begin{equation}\label{K:surf:sat}
                 \|\nabla f_b\|_1=P_i-o(P_i).
\end{equation}
Indeed $\|f_b-u\|_1\le C_d bP_i$ by the segment bound. Thus
$\|\nabla f_b\|_1\ge T_{f_b}(t)\ge T_{E_i}(t)-C_d b P_i/t$.
Take the lower limit after division by $P_i$ and then send
$t$ to infinity. The reverse bound follows by convolution.

\subsection{Orientation}

For a radial weight $K(z)$ equal to $G(z)$ or $\Delta G(z)$ we have
\begin{equation}
 P_i^{-1}\int K(z)\int |u(x)-u(x-z)|\,dx\,dz
                       \longrightarrow\int K(z)|z_1|\,dz.\label{K:surf:radial}
\end{equation}
This holds first for indicators of centered balls by the hypothesis, then for continuous radial weights by approximation in $L^1(|z|\,dz)$ and the bound $P_i|z|$ for the inner integral.

We need actual control of the orientation of a typical tangent plane. Integration by parts gives
\[
  P_i^{-1}\int n(y)\cdot\nabla f(y)\,d\mu(y)
   = (2P_i)^{-1}\int \Delta G(z)\int |u(x)-u(x-z)|\,dx\,dz
                      \longrightarrow \phi(0).
\]
Here $\int\Delta G=0$, and the last calculation uses the second derivative of $|z_1|$. At each such $y$ the shortfall from $\phi(0)$ on the left before averaging equals
\[
 \int |z\cdot n(y)|G(z)
         |u(y+z)-\mathbf1_{\{z\cdot n(y)>0\}}|\,dz.
\]
Thus on every fixed ball of radius $R$ the error of the tangent half-space in $L^1$, averaged in $\mu/P_i$, tends to zero. Discard the strip $|z\cdot n(y)|\le a$ at cost $O_R(a)$, then let $a\downarrow0$. By convolution and Gaussian tails, on every fixed ball of shifts $z$, $f(y+z)$ and $\nabla f(y+z)$ approach $\Phi(z\cdot n(y))$ and $\phi(z\cdot n(y))n(y)$ uniformly in the shifts in mean with respect to $\mu/P_i$.

The identical reasoning for convolution at scale $b>0$ gives
uniform convergence in mean on each bounded set of shifts to
$\Phi(z\cdot n(y)/b)$ and $b^{-1}\phi(z\cdot n(y)/b)n(y)$,
respectively.

\subsection{Integrating the profile}

Let $F:[0,1]\to[0,1]$ be smooth, zero near zero and one near
one. To compute $\int|\nabla F(f)|^2$ insert $\nabla f=G*Du$ in one factor. After division by $P_i$ this gives the $\mu/P_i$ average of
\[
  \int G(z) F'(f(y+z))^2\, n(y)\cdot\nabla f(y+z)\,dz.
\]
The limit is $\int \phi(t)^2 F'(\Phi(t))^2\,dt$, by the preceding convergence and rotation invariance.

To compute the mass term consider any bounded continuous $p$ vanishing near one and $q$ vanishing near zero. We claim
\begin{equation}
 \begin{split}
 P_i^{-1}\int\big(u\,p(f)+(1-u)q(f)\big)
   \ \longrightarrow\ \int_0^\infty p(\Phi(t))dt+\int_{-\infty}^0 q(\Phi(t))dt .
 \end{split}\label{K:surf:level}
\end{equation}
For the first term put $\psi(v)=p(v)/(1-v)$, extended by zero at one. Insert the convolution for $1-f$. This gives the integral in $G(z)dz$ of
\[
       P_i^{-1}\int (u(x)-u(x-z))_+\psi(f(x))\,dx.
\]
For each $z$ the measure with density $(u(x)-u(x-z))_+$ is dominated by the positive measure acting on a test $a$ by
\[
          \int (z\cdot n(y))_+\int_0^1 a(y+lz)\,dl\,d\mu(y).
\]
Indeed before positive parts this is the identity for the signed difference by differentiation of translated smooth tests. The averaged excess mass is $o(P_i)$ by \eqref{K:surf:radial} with $K=G$, since the positive and negative differences have equal integrals, and the Gaussian mean of $(z\cdot n)_+$ is $\phi(0)$. We may therefore replace the first measure by the second and use the oriented convergence. This gives
\[
  \int_0^\infty \phi(a)\int_0^a \psi(\Phi(t))\,dt\,da
      =\int_0^\infty p(\Phi(t))\,dt.
\]
The negative difference gives the other term with $q(v)/v$ and the negative half-line. This proves \eqref{K:surf:level}.

In particular $O=\{f>1/2\}$ satisfies $|O\triangle U|=o(M)$.
Indeed bound the mismatch of $u$ with $\mathbf1_O$ by
continuous majorants of the two step errors in \eqref{K:surf:level}.
Their limiting integrals approach zero as the transition widths
shrink, since $\Phi$ crosses $1/2$ at a single point. Now use
$|U\triangle E_i|=o(M)$.

Taking $p=(1-F)^2$, $q=F^2$ and using the gradient calculation
gives, for any $s>0$,
\begin{equation}\label{K:surf:test}
 \frac{\|F(g)-\mathbf1_U\|_2^2+s\|\nabla F(g)\|_2^2}{M}
 \ \longrightarrow\
 \int_{\mathbb R}\left(|F(\Phi(t))-\mathbf1_{\{t>0\}}|^2+
                        s|(F\circ\Phi)'(t)|^2\right)dt .
\end{equation}
Indeed replacing $u,f$ by $\mathbf1_U,g$ changes the numerator
by $o(M)$, by $L^1$ bounds on the change of the indicator and
of its convolution and first derivatives, and uniform boundedness
of the factors.

\section{Paths meeting the boundary}

We first evaluate the exit loss for the smoothed set $O$ along
an arbitrary continuous path starting at zero.
Let $Z$ be a compact connected set of displacements containing zero, $R=\max_Z |z|$. Set
\[
  Q_i(x)=\mathbf1_{\{f(x)>1/2,\ \min_{z\in Z} f(x+z)\le1/2\}},
       \qquad b=1+R,\qquad K=G_b*\mu .
\]
Then $Q_i\le C_d b^d K$. In fact whenever $Q_i(x)=1$ there is $z\in Z$ with $f(x+z)=1/2$. At a fixed sufficiently large radius around $x+z$ both phases have volume bounded below by the Gaussian formula. The relative isoperimetric inequality gives a fixed positive lower bound on $\mu$ in that ball. The Gaussian $G_b(x-\cdot)$ is at least $c_d b^{-d}$ there.

Put $a_i=\min(C_d b^d,Q_i/|\nabla f_b|)$, using the first value at positive numerator and zero denominator and zero at zero numerator. Since $|\nabla f_b|\le K$,
\[
 \left|\int Q_i-\int a_i K\right|
              \le C_d b^d\int(K-|\nabla f_b|)=o_Z(P_i)
\]
by \eqref{K:surf:sat}. Now $\int a_i K$ is the integral against $d\mu(y)$ of $\int G_b(v)a_i(y+v)\,dv$. For each normal $n=n(y)$ the corresponding flat ratio is
\[
  \frac{\mathbf1_{\{0<v\cdot n\le m_Z(n)\}}}
            {b^{-1}\phi(v\cdot n/b)},\qquad
                 m_Z(n)=\max_{z\in Z}(-z\cdot n).
\]
It is already bounded by the truncation level $C_d b^d$ after increasing $C_d$. The integral of this ratio against $G_b$ equals $m_Z(n)$ by integrating perpendicular variables first.

Replacing $a_i$ by the flat ratio in the double integral costs $o_Z(P_i)$. To check this, discard large $|v|$ by the truncation and Gaussian tails. On the remaining ball the model denominator is bounded away from zero, and the two indicators agree under uniform convergence outside thin strips about $v\cdot n=0$ and $v\cdot n=m_Z(n)$. The Gaussian measures of those strips tend uniformly to zero with their thickness. Use the two local convergence statements above in mean over centers, on the ball enlarged by $R$. This proves
\begin{equation}
              \int Q_i=\int m_Z(n)\,d\mu+o_Z(P_i),\qquad
              \int Q_i\le C_d(1+R)^d P_i .\label{K:surf:path}
\end{equation}

\subsection{Both heat coefficients}

Use the range $Z$ of Brownian motion with generator $\Delta$ up to time $t$, or that of its bridge from zero to zero in the same time. The mean of $\int Q_i$ is respectively $B_{O}(t)$ or $J_{O}(t)$ by killing. For completeness, on smooth bounded sets the stopped
heat equation gives the killed semigroup by applying It\^o's
formula to a backward heat solution with smooth compactly
supported terminal data and zero boundary values. Conditional
on its midpoint, a bridge from an interior $x$ to itself consists
of two independent bridges from $x$ to that midpoint, the second
one run in reverse. The midpoint density is the square of the
free kernel at half time divided by its diagonal at full time.
Multiplying by the two conditional survival probabilities and
integrating gives the integral of the square of the killed kernel
at half time divided by the same free diagonal. This is precisely
the normalized Dirichlet diagonal by the semigroup identity.
For arbitrary open sets use increasing smooth bounded exhaustion.
A continuous path staying inside has compact range inside a
single member. The resolvents converge strongly by variational
projection onto increasing form subspaces with dense union,
hence the heat operators converge strongly by the continuous
functional calculus. The traces converge by min--max and
compact approximation of each finite-dimensional trial space,
using monotone convergence of the eigenvalue sums. Both ranges have Gaussian maximum tails. For the motion the mean of $m_Z(n)$ is $2\sqrt{t/\pi}$, and for the bridge it is $\sqrt{\pi t}/2$ since the tail at $a>0$ is $e^{-a^2/t}$ by reflection. Both are independent of $n$. Thus \eqref{K:surf:path} gives the sharp coefficients on $O$ by dominated convergence.

For a lower bound on the actual set $U_i$ take finitely many path displacements $z_j$, including zero. The volume lost by checking just these points is the integral of
$\max_j(\mathbf1_{U_i}(x)-\mathbf1_{U_i}(x+z_j))$. For each fixed number of points replacing $U_i$ by $E_i$ costs $o(M_i)$. Convolution by $G_a$ and Jensen give the lower bound
\[
 \int\max_j(-z_j\cdot\nabla f_a(x))\,dx
                         -C_d P_i a^{-1}\sum_j |z_j|^2 -o(M_i),
\]
by Taylor with integral remainder and $\|\nabla^2 f_a\|_1\le C_d P_i/a$. For either probability law use fixed dyadic times. By rotation invariance the expectation of the first term equals $\int|\nabla f_a|$ multiplied by the expected maximum of the negative first coordinate over those times. First pass to the lower limit over $i$, then let $a\to\infty$ in \eqref{K:surf:sat}, then increase the grids. This yields both sharp lower limits on $U_i$.

Consequently, any open set $S=S_i\supset U_i\cup O$ with
$|S\setminus O|=o(M)$ has both sharp heat limits. Indeed
\eqref{K:surf:step} gives the same translation hypothesis so
the lower bounds just proved apply to $S$. For upper bounds
use monotonicity of survival from $O$, paying at most the
added volume. This applies in particular to $S=U_i\cup O$.
Fatou's lemma gives the stated lower limit for $D_U$. On $S$ use
dominated convergence since $B_S(t)$ is increasing and concave
in $t$ by spectral expansion, so
$B_S(t)\le \max(1,t)B_S(1)$. The constant equals
$2\Gamma(3/2)/\sqrt\pi=1$.

\section{From heat trace to all positive orders}\label{K:surf:transfer}

Let $\nu=d/2$. We record the estimates from Theorems~\ref{ht:comparison},
\ref{ds:main} and \ref{lc:main}, Corollaries~\ref{ht:trace} and \ref{lc:all} that we use.
For any finite positive volume open set $Y$,
\begin{align}
 D_Y(t/6)&\le J_Y(t)\le7D_Y(t/6),\label{K:surf:hbound}\\
 |F_0(Y,E)|&\le616 D_Y(d/(12E)),&
 F_0(Y,E)&\le32 F_1(Y,E).\label{K:surf:count}
\end{align}
In the last bound the count estimate from Theorem~\ref{lc:main}
uses time $(d+2)/(12E)$, at which the loss is at most $F_1$.
For orders at least one and energies strictly above the first
Weyl prediction, the discrete Weyl comparison is strict.
All estimates use Dirichlet conditions. In particular
$D_Y(s)\le\max(1,s/t)D_Y(t)$ by the variational formula.

Consider a sequence $Y_i$ with the sharp limit for $J$ in
\eqref{K:surf:three} for every $t>0$. In particular $D_{Y_i}(1)=O(M_i)$.
Then $F_0(Y_i,x)/M_i=O(1+x^{-1})$. Against every function of
$L^1((0,\infty),(1+x^{-1})dx)$ we have
\begin{equation}\label{K:surf:weak}
                 F_0(Y_i,x)/M_i\ \longrightarrow\ a_0 x^{-1/2}
\end{equation}
in the sense of integration with respect to $dx$. Indeed against
\[
             k_t(x)=t^{\nu+1} x^\nu e^{-tx}/\Gamma(\nu+1)
\]
the integral on the left is $J_{Y_i}(t)/M_i$, by integrating
the count, and on the right it is $\sqrt{\pi t}/2$. The span
of these tests even for positive integer $t$ is dense in the
indicated space. An annihilating bounded function $h$ would
give a finite signed measure
$h(x)(1+x^{-1})x^\nu e^{-x}dx$ whose image on $[0,1]$ under
$x\mapsto e^{-x}$ annihilates every polynomial. Such a measure
vanishes, proving density by duality.

For $E>0$ and $\sigma>0$, integrate against the density of $E Z$
where $Z$ has beta parameters $\nu+1,\sigma$. The integral on the
left is $F_\sigma(Y_i,E)/M_i$ by integrating each step, and on
the right it is $a_\sigma/\sqrt E$. This convergence is uniform
for $(E,\sigma)$ in compact subsets of $(0,\infty)^2$, since
the tests vary continuously in the weighted norm. Indeed at
$E=1$ this is dominated convergence, and dilation is strongly
continuous by approximation by compactly supported continuous
functions with support away from zero.

This gives all positive-order limits on the containing sets $S$
above. Domain monotonicity and $|S\setminus U|=o(M)$ now give
the asserted lower limits on $U$ at every positive order.

\section{The cost of an interior obstacle}\label{K:surf:cost}

In this section $S$ is any open set of finite positive volume,
$U\subset S$ is open and $K\subset S\setminus U$ is compact.
Allow $U=\varnothing$ with zero spectral sums. Put
$C=\operatorname{cap}_1(K)$ and $Z_\sigma=R_\sigma(S,1)-R_\sigma(U,1)$.
All statements are at energy one. They apply at energy $E>0$
by dilation by $\sqrt E$, with the Riesz sum multiplied by $E^\sigma$
on returning to the original domain.

\begin{proposition}\label{K:surf:obstacle}
For every $\delta>0$ there exist $L=L(d,\delta)>1$ and $c_{d,\delta}>0$ with the following
property. Let $S\subset\mathbb R^d$ be open of finite positive volume, let $U\subset S$ be open and $K\subset S\setminus U$ compact, and put
$C=\operatorname{cap}_1(K)$ and $Z_\sigma=R_\sigma(S,1)-R_\sigma(U,1)$. Suppose for each $x\in K$ there exists a unit vector $n$
such that
\begin{equation}\label{K:surf:ball}
      B_L(x)\cap\{y:(y-x)\cdot n>-\delta\}\subset S ,
\end{equation}
where $B_L(x)$ is the ball of radius $L$ about $x$. Then for all $\sigma>0$,
\begin{equation}\label{K:surf:ocost}
 Z_\sigma\ge c_{d,\delta}\sigma\,2^{-\max(\sigma-1,0)} C .
\end{equation}
The upper bounds do not need \eqref{K:surf:ball}. If $K\subset S$ is any compact set and $U=S\setminus K$, then
\[
  Z_\sigma\le
  \begin{cases}
     C_d C,&\sigma\ge1,\\
     C_d C^\sigma(D_S(1)+C)^{1-\sigma},&0<\sigma<1.
  \end{cases}
\]
\end{proposition}
\begin{proof}
\emph{Lower bound.}
Write $m(t)=R_0(S,t)-R_0(U,t)$ and let $v_j$ denote an orthonormal Dirichlet eigenbasis of $S$ with eigenvalues $\lambda_j$. Take $a=1/4$, $b=1/2$. Under \eqref{K:surf:ball}, $\sum_{\lambda_j\le a}|v_j(x)|^2\ge c_{d,\delta}>0$ for $x\in K$. Indeed the diagonal heat kernel at $x$ in the tangent half-space in \eqref{K:surf:ball} is $(4\pi t)^{-d/2}(1-e^{-\delta^2/t})$. At a sufficiently large fixed $t$ it exceeds four times the upper bound $e^{-at/2}(2\pi t)^{-d/2}$ for the tail above $a$ on $S$. Cutting by the ball loses at most half the half-space value for sufficiently large $L$ by the Brownian bridge maximum bound. Use monotonicity from the cut half-space and the heat kernel expansion. In detail, the diagonal expansion
follows by expanding the kernel row at half time in the eigenbasis,
using interior continuity. The high modes cost at most
$e^{-at/2}$ times the diagonal at half time, and the remaining
heat weights are bounded above by one.

Let $P$ project in $L^2(S)$ onto the extended modes of $U$ strictly below $b$. For $J=\int_0^b m$ the first-mean identity, obtained by writing $R_1(U,b)$ as
the trace of $b-A_S$ in forms on the range of $P$, gives
\[
 J=\sum_{\lambda_j<b}(b-\lambda_j)\|(I-P)v_j\|_2^2
                +\sum_{\lambda_j>b}(\lambda_j-b)\|Pv_j\|_2^2 .
\]
The first sum controls the squared $L^2$ error through $a$ with factor four. The sum of squared gradient errors through $a$ is at most $b$ times that squared error plus the second sum by expanding in the $S$ eigenbasis and applying Bessel. In fact the sum over $\lambda_j\le a$
of the squared coefficients at a fixed $\lambda_l>b$ is
$\sum_{\lambda_j\le a}|\langle v_j,Pv_l\rangle|^2\le
\|Pv_l\|_2^2$. Approximate $Pv_j$ by compact smooth $w_j$ in $U$ with arbitrarily small total squared $H^1$ error. After zero extension the norm of the vector $(v_j-w_j)_{\lambda_j\le a}$ has squared $H^1$ norm at most $7J+o(1)$ and is at least $\sqrt{c_{d,\delta}}$ on $K$. By continuity near $K$ a fixed multiple tests the capacity. Thus $C\le C_{d,\delta}J$. The lower bound of $\sigma(1-t)^{\sigma-1}$ on $0<t<b$ proves \eqref{K:surf:ocost}.

\emph{Upper bounds.}
Here $U=S\setminus K$. Write $D=D_S(1)$.
Take an admissible $0\le u\le1$ by clipping, and put $w=\cos(\pi u/2)$. For every normalized Dirichlet mode $v_j$ of $S$ with $\lambda_j\le1$, $wv_j\in H^1_0(U)$. Indeed $v_j$ is bounded by heat domination. Approximate in $H^1_0(S)$ by uniformly bounded compact tests converging also almost everywhere, using truncation. Multiplication by $w$ is then legitimate by dominated convergence against $|\nabla w|^2$, and vanishing on a neighborhood of $K$ allows compact approximation inside $U$. Likewise $w^2v_j$ tests the equation in $S$.

For $0<t\le1$, use the trials $w v_j$ for $\lambda_j<t$. Their summed rank-one operator is a contraction, and
\[
 t\|wv_j\|_2^2-\|\nabla(wv_j)\|_2^2
    =(t-\lambda_j)\|wv_j\|_2^2-\int |v_j|^2|\nabla w|^2 .
\]
By $1-w^2\le\pi^2 u^2/4$, $|\nabla w|\le(\pi/2)|\nabla u|$ and the local spectral density bound $e(4\pi)^{-d/2}$ we obtain, after taking the infimum over $u$,
\[
     0\le R_1(S,t)-R_1(U,t)\le C_d C .
\]
In particular if $m(t)=R_0(S,t)-R_0(U,t)$ for the inclusive counts, then $m\ge0$ by min--max and $\int_0^1 m\le C_d C$. For $\sigma>1$ integrate $m$ against $\sigma(1-t)^{\sigma-1}$. To give the claimed uniform constant, for $1<\sigma\le2$ bound this weight by two. For $\sigma\ge2$ repeat the trial estimate using the density bound $C_d t^{d/2}$ at energies below $t$. This bounds $\int_0^t m$ by $C_d t^{d/2} C$. Integration by parts gives $Z_\sigma\le C_d C$ uniformly, since $t^{d/2}\le t$ and
$\sigma(\sigma-1)\int_0^1 t(1-t)^{\sigma-2}dt=1$.

The resolvent loss $D_U(1)$ is at most $C_d(D+C)$. Test with $wv$ for $v$ the minimizer on $S$ in $[0,1]$. Indeed $1-wv=(1-v)+(1-w)v$, with $|1-w|\le (\pi/2)u$, and use the product rule. By \eqref{K:surf:count}, variational scaling and $|K|\le C$, we have $m(t)\le C_d(D+C)$ for $1/2\le t\le1$. If $C=0$ then $m=0$ a.e. on $(0,1)$ and all $Z_\sigma$ vanish. Otherwise split the integral at $1-h$, $h=C/(2(D+C))$. The earlier portion costs at most $C_d C h^{\sigma-1}$ and the later at most $C_d(D+C)h^\sigma$ for $0<\sigma<1$. This proves the upper bounds.
\end{proof}

\paragraph{Perforations with small local volume.}
Continue with $U=S\setminus K$ and fix $\sigma>0$. Under \eqref{K:surf:ball} there is $\eta=\eta(d,\delta,\sigma)>0$ such that if every unit lattice cube contains at most volume $\eta$ of $K$, then
\[
           L_{\sigma,d}|U|-R_\sigma(U,1)
              \ge L_{\sigma,d}|S|-R_\sigma(S,1)
                   +\tfrac12 c_{d,\delta}\sigma
                               2^{-\max(\sigma-1,0)} C .
\]
Indeed take $p=2d/(d-2)$ if $d>2$ and $p=4$ if $d=2$. For any admissible $u$ in the capacity test and any unit cube $Q$, $|K\cap Q|\le \eta^{1-2/p}\|u\|_{L^p(Q)}^2\le C_d\eta^{1-2/p}\|u\|_{H^1(Q)}^2$. Sum and take the infimum. Choosing $\eta$ small enough lets \eqref{K:surf:ocost} absorb the volume lost. In particular, if $R_\sigma(S,1)\le L_{\sigma,d}|S|$, then the same bound holds for $U$. Thus at positive orders this works with an arbitrarily large total obstacle volume if it is sufficiently sparse, even on sets of very large volume. The coefficient in \eqref{K:surf:ocost} degenerates as $\sigma$ decreases to zero. No such assertion for the count follows.

\section{Detecting equality}\label{K:surf:detect}

\subsection{An enlarged comparison set}

Return to the notation of the moving domains in Section~A2.
Fix $0<\tau<1/2$, let $K=U^c\cap\{g\ge1/2+\tau\}$, and put $O=\{f>1/2\}$. For each fixed $L>1$, there exists an open
$S\supset U\cup O$ with $|S\setminus O|=o(M)$ such that for every $x\in K$ and some unit vector $e$,
\begin{equation}
       B_L(x)\cap\{y:(y-x)\cdot e>-\delta\}\subset S                \label{K:surf:half}
\end{equation}
with $\delta>0$ depending only on $\tau$. By the path comparison and Section~\ref{K:surf:transfer}, $S$ has the same translation hypothesis and the three sharp heat limits by comparison from $O$. Thus all positive Riesz means on $S$ have sharp limits.

Here are details of \eqref{K:surf:half}. Choose $\delta>0$ with $\Phi(2\delta)<1/2+\tau/4$. In $\{g\ge1/2+\tau/2\}$ the volume where $f<1/2+\tau/3$ is $o(M)$ by $\|f-g\|_1=o(M)$. Choose $\alpha>0$ small depending on $L$. At $f(x)>1-\alpha$ one has $f(x+z)>1/2$ on $|z|\le 2L$, by Cauchy--Schwarz for the Gaussian likelihood ratio giving $1-f(x+z)\le e^{|z|^2/2}\sqrt{1-f(x)}$.

For every fixed $\epsilon>0$, outside volume $o(M)$ on $1/2+\tau/3\le f(x)\le1-\alpha$, there exist $s\in\mathbb R$ and a unit $e$ such that
\[
            \sup_{|z|\le2L}|f(x+z)-\Phi(s+z\cdot e)|<\epsilon.
\]
Indeed on this band $u(1-f)+(1-u)f$ is bounded below. It equals the average of $|u(x)-u(x-z)|$ against $G_1(z)dz$. As in the proof of \eqref{K:surf:level}, the absolute difference measure is dominated by the integral of translates of $|z\cdot n(y)|d\mu(y)$ at $x=y+l z$, $0\le l\le1$. The contribution of $|z|>A$ is at most $\mu(\mathbb R^d)\int_{|z|>A}|z|G_1(z)dz$. For fixed $A$, the oriented profile estimate on the ball of radius $2L+A$ makes the contribution of failures $o(M)$ on the remaining shifts, by taking $s=l z\cdot n(y)$ and $e=n(y)$. Send $A$ to infinity.

Take $\epsilon<\min(\tau/12,\Phi(\delta)-1/2)$. Then $s>2\delta$ and we get \eqref{K:surf:half} in $O$ with $2L, \delta$ for all points with $g\ge1/2+\tau/2$ except volume $o(M)$. For the conclusion with radius $L$ and depth $\delta/2$, a failing center of $K$ has a whole ball of fixed radius $r$ of failures for the stronger statement. Take $r<\min(L,\delta/2)$ small enough by the uniform Lipschitz bound on $g$. A maximal disjoint family of such balls has $o(M)$ members, and their doubled balls cover all failing centers. Add the balls enlarged to radius $2r+L$ to $U\cup O$. This proves \eqref{K:surf:half}, renaming the depth.

\subsection{The cost of nonzero capacity}

For any fixed $b>0$, choose $L$ in \eqref{K:surf:half} sufficiently
large for Proposition~\ref{K:surf:obstacle} to apply after dilation
by $\sqrt b$ with depth $\sqrt b\,\delta$. Write
$m(x)=R_0(S,x)-R_0(U,x)\ge0$. We obtain
\begin{equation}\label{K:surf:gap}
 \int_0^b m(x)\,dx=R_1(S,b)-R_1(U,b)\ge c_{b,d,\tau}
                  \operatorname{cap}_1(K).
\end{equation}
Indeed $\operatorname{cap}_1(\sqrt b K)=b^{d/2}
\operatorname{cap}_{1/\sqrt b}(K)$, comparable for fixed $b$
to $\operatorname{cap}_1(K)$ by the definition of the norm.
For $\sigma,E>0$, take $b=E/2$. The weight
$\sigma(E-x)^{\sigma-1}$ is bounded below by a positive constant
on $0<x<b$, so \eqref{K:surf:gap} gives the required extra term
for $F_\sigma(U,E)$ by the sharp limit on $S$ and the negligible
volume change.

For the three heat quantities take $b=1$. Write $v=|S\setminus U|$,
and for $t>0$ put
\[
 h(t)=v+B_U(t)-B_S(t),\qquad j(t)=v+J_U(2t)-J_S(2t).
\]
Then
\begin{equation}\label{K:surf:bridge}
 2^{1+d/2} h(t)\ge j(t)
       =(8\pi t)^{d/2}\,2t\int_0^\infty e^{-2tx}m(x)\,dx
       \ge c_{d,\tau,t}\operatorname{cap}_1(K).
\end{equation}
For the first inequality write $p,q$ for the zero-extended
heat kernels on $S,U$ at $t$. Then $h(t)=\iint(p-q)$ and
$j(t)=(8\pi t)^{d/2}\iint(p-q)(p+q)$ by the semigroup identity.
Use $p\ge q\ge0$ and $p+q\le 2(4\pi t)^{-d/2}$. The equality
in \eqref{K:surf:bridge} follows by integrating the counts,
and the last bound uses \eqref{K:surf:gap}. Its constant may
be chosen uniformly for $t$ in a compact interval of positive
times. This proves the extra cost for $B,J$. Integrating
$h(su)$ against $e^{-u}du$ gives the same conclusion for $D(s)$
by retaining just $1\le u\le2$ and using $h\ge0$ elsewhere.
Here we always subtract $v=o(M)$ and use the sharp limits on $S$.

\subsection{Sufficiency of the capacity condition}

Conversely assume the capacity condition of
Theorem~\ref{K:surf:moving}. For any $s,\epsilon>0$ choose a
smooth function $W:\mathbb R\to[0,1]$ vanishing on $(-\infty,a]$
for some $a>0$, equal to one beyond a finite radius, with
\[
        \int_0^\infty((1-W)^2+s|W'|^2)\,dt\le\sqrt s+\epsilon.
\]
Indeed $(1-\exp(-t/\sqrt s))_+$ has energy $\sqrt s$. Translate
slightly to the right, cut the exponential tail smoothly to one,
and mollify at less than half the translation. Put
$F=W\circ\Phi^{-1}$, extended by constants at the endpoints.
Choose $0<\tau<1/2$ so $F=0$ on $[0,1/2+\tau]$. Then $F(g)$
has compact support since $g$ vanishes at infinity.
The set $K=U^c\cap\{g\ge1/2+\tau\}$ is likewise compact.
Choose $0\le v_i\le1$ equal to one almost everywhere near $K$
with $\|v_i\|_{H^1}^2=o(M)$ by the capacity assumption and
truncation. Then $(1-v_i)F(g)$ has compact support in $U$
and is admissible in the definition of $D_U(s)$.
Its $H^1$ distance to $F(g)$ is $o(\sqrt M)$ since the
multipliers $F(g)$ are uniformly bounded with bounded gradients
for the fixed profile. By \eqref{K:surf:test} and the triangle
inequality,
\[
          \limsup D_U(s)/M\le\sqrt s+\epsilon.
\]
Letting $\epsilon$ decrease to zero gives equality at every $s$.

Take $S=U\cup O$ in the definitions of $h,j$. Its sharp
limits and $v=o(M)$ now give
$\int_0^\infty e^{-t} h(t)\,dt=o(M)$. Here $h\ge0$.
The functions $B_U/M$ and $B_S/M$ are increasing and concave
and uniformly bounded on compact time intervals, since
$B_U(t)\le e D_U(t)$ and likewise for $S$. Thus $h/M$ is
equicontinuous on compact subintervals of $(0,\infty)$, giving
$h(t)/M\to0$ at each positive time. By the first inequality
in \eqref{K:surf:bridge} this gives $j(t)/M\to0$ as well.
Consequently $U_i$ have all three sharp heat limits.
Section~\ref{K:surf:transfer} gives every positive spectral order,
completing the proof of Theorem~\ref{K:surf:moving}.

\section{Individual ranks in every fixed relative window}\label{K:surf:ranks}

Recall $\nu=d/2$. Set $L=L_{0,d}$, $A_\sigma=a_\sigma$, $A=a_0$, and
$V_i=|U_i|$. We use the record argument of Section~\ref{rk:section}
on the larger sets constructed above. Their sharp leading
correction lets us work in arbitrarily short fixed relative
windows without requiring equality for the original sets.

\begin{theorem}\label{K:surf:individual}
Let $d\ge2$ and let $U_i\subset\mathbb R^d$ be open sets of finite positive volume $V_i$ that satisfy \eqref{K:surf:flat}, with
$M_i=T_{U_i}(1)$. Let $\nu=d/2$, $L=L_{0,d}$, $A=a_0$ and $A_\sigma=a_\sigma$. Put $N_i=L V_i$, $P_x=(x/N_i)^{1/\nu}$, which is the prediction of Weyl's law for the eigenvalue of rank $x$ of $U_i$, and
\[
                q_i(x)=\frac{A M_i}{V_i\sqrt{P_x}} .
\]
For every $b>1$ and $0<\epsilon<1/2$, for all large $i$ there are disjoint blocks of consecutive integers in $[N_i,bN_i]$ with at least
\begin{equation}
 \frac{\epsilon(b-1)N_i}{4096}\quad\text{integers altogether and at least}
 \quad \frac{\epsilon N_i q_i(bN_i)}{16}\quad\text{integers per block}.  \label{K:surf:r2}
\end{equation}
Every such integer $j$ satisfies
\begin{equation}
        \lambda_j(U_i)>P_{j(1+(1-\epsilon)q_i(j))}.                    \label{K:surf:r3}
\end{equation}
For all $E$ in the closed interval from $P_j$ to this last prediction and all real $\sigma\ge0$ we have
$R_\sigma(U_i,E)<\sum_{n\ge1}(E-P_n)_+^\sigma$, where for $\sigma=0$ the right side is the number of $n\ge1$ with $P_n\le E$. For these $E$ we also have
\begin{equation}
             F_\sigma(U_i,E)\ge
                        \frac{\epsilon}{8} A_\sigma M_i E^{-1/2}
                                       \quad(0\le\sigma\le1).         \label{K:surf:r4}
\end{equation}
For every such $j$, $j q_i(j)=\tfrac14 L_{0,d-1}M_i P_j^{(d-1)/2}$ is the usual perimeter correction to the count at energy $P_j$, with $M_i$ in place of the perimeter.

\end{theorem}

\begin{corollary}\label{K:surf:fixedranks}
Let $d\ge2$ and let $U\subset\mathbb R^d$ be open of finite positive volume $V$ and finite distributional perimeter $P$. Put $P_x^U=(x/(L_{0,d}V))^{2/d}$, the prediction of Weyl's law for the eigenvalue of rank $x$ of $U$. For every $b>1$ and $0<\epsilon<1/2$ and all sufficiently large $N$, at least $\epsilon(b-1)N/8192$ integers $j$ in $[N,bN]$ satisfy
\[
 \lambda_j(U)>P^U_{\,j+(1-\epsilon)c(j)},\qquad c(j)=\tfrac14L_{0,d-1}P\,(P_j^U)^{(d-1)/2}.
\]
\end{corollary}

Here $c(j)$ is the usual perimeter correction to the count at energy $P_j^U$, and $c(j)=j\,AP/(V\sqrt{P_j^U})$. To deduce the corollary, let $N\to\infty$ through real values and use $U_i=kU$, $k=(N/(LV))^{1/d}$. By the translation formula for variation, $T_U(r)\to P$ as $r\downarrow0$. Indeed the directional difference quotient tends to directional total variation by duality with test functions and the segment upper bound, and averaging gives the chosen normalization. Thus \eqref{K:surf:flat} holds and $M_i\sim k^{d-1}P$. On returning to $U$, the factor $q_i(j)$ in \eqref{K:surf:r3} is asymptotic uniformly in the window to $A P/(V\sqrt{P_j^U})$, where $P_j^U=(j/(LV))^{1/\nu}$. One may use this last exact factor with $1-\epsilon$ in \eqref{K:surf:r3} by starting with $\epsilon/2$, which halves both lower bounds in \eqref{K:surf:r2} and the constant in \eqref{K:surf:r4}. This proves the corollary. Even without finite perimeter, the same assertion with $P$ replaced by $T_U(1/k)$ follows directly when $T_U$ is slowly varying at zero, that is, $T_U(cr)/T_U(r)\to1$ for every fixed $c>0$ as $r\downarrow0$. This allows divergence to infinity.

\begin{proof}[Proof of Theorem~\ref{K:surf:individual}]
Use $S_i=U_i\cup O_i$, where $O_i$ denotes the set $O$ for
the $i$th index. By Section~\ref{K:surf:transfer} we have
\begin{equation}
 \frac{F_\sigma(S_i,E)}{M_i}\longrightarrow A_\sigma E^{-1/2}
                                      \qquad(\sigma>0).              \label{K:surf:r5}
\end{equation}
Consequently
\begin{equation}
 \widehat F_\sigma(E)=V_i-
           \frac{R_\sigma(S_i,E)}{L_{\sigma,d}E^{\nu+\sigma}},
 \qquad
 \frac{\widehat F_\sigma(E)}{M_i}\longrightarrow A_\sigma E^{-1/2}
                   \qquad(\sigma>0) .                                \label{K:surf:r6}
\end{equation}
Convergence is uniform on compact subsets of $(0,\infty)^2$ in $(\sigma,E)$ by norm compactness of the beta tests. We deliberately use $V_i$ instead of $|S_i|$ in \eqref{K:surf:r6}. This changes each normalized deficit by $o(M_i)$ and gives $F_\sigma(U_i,E)\ge\widehat F_\sigma(E)$ by monotonicity, also at zero with the closed count.

\paragraph{Records in a compact energy range.}

Suppress the index $i$ on $N_i,M_i,V_i,q_i$. Put $\rho=\nu+1/2$,
\[
 H(E)=L_{1,d} E^{\nu+1}\widehat F_1(E),\qquad
 f(t)=\frac{H(t^{1/\nu})}{L A M}
             -(1-\epsilon/8)\frac{t^{1+1/d}}{\rho},\qquad
 m(t)=\max_{1/2\le s\le t} f(s).
\]
Since $L_{1,d} A_1=L A/\rho$, both $f$ and $m$ converge uniformly on $[1/2,b]$ to $\epsilon t^{1+1/d}/(8\rho)$ by \eqref{K:surf:r6}. The two functions are Lipschitz there for each $i$. On the middle half $J$ of $[1,b]$ let $B$ be the points where $m'>0$, both derivatives exist and $t^{1/\nu}$ is off the spectrum of $S_i$. There $m=f$ and $m'=f'$, so $t$ is a record of $f$, that is, $f(s)\le f(t)$ for $1/2\le s\le t$. Writing $E=t^{1/\nu}$ and $x=tN$ we get
\begin{equation}
  \widehat F_0(E)\ge(1-\epsilon/8)A M E^{-1/2},\qquad
          0<t^{-1/d}m'(t)\le64/\nu .                                 \label{K:surf:r7}
\end{equation}
Off the spectrum $H'(E)=L E^\nu\widehat F_0(E)$. Thus the first term of $f$ has derivative $E\widehat F_0(E)/(\nu A M)$. For the upper bound use \eqref{K:surf:count} to bound $\widehat F_0(E)\le32 F_1(S_i,E)$, then \eqref{K:surf:r5} uniformly and $A_1/A\le4/3$. Integrating $t^{-1/d}m'(t)$ on $J$ by parts gives $(\epsilon/(8\nu)+o(1))|J|$ by the uniform convergence, since $(1+1/d)/\rho=1/\nu$. Consequently $|B|\ge(\epsilon/1024-o(1))(b-1)$.

For $t\in B$ and $2^{-1/\nu} E\le u\le E$ this record property gives
\begin{equation}
 H(u)-H(E)\le(1-\epsilon/8)\frac{L A M}{\rho}(u^\rho-E^\rho)           \label{K:surf:r8}
\end{equation}
since $u^\nu\ge1/2$. For $0<\sigma<1$, compare with the derivative of $G(u)=(1-\epsilon/8)L A M u^\rho/\rho$ in the integral with weight $\sigma(E-u)^{\sigma-1}$. Integration by parts gives
\begin{multline}
 L_{\sigma,d}E^{\nu+\sigma}\widehat F_\sigma(E)
 -(1-\epsilon/8)L_{\sigma,d} A_\sigma M E^{\rho+\sigma-1}\\
 = \sigma E^{\sigma-1}(H(E)-G(E))
   +\sigma(1-\sigma)\int_0^E
      \frac{H(E)-G(E)-H(u)+G(u)}{(E-u)^{2-\sigma}}\,du .               \label{K:surf:r9}
\end{multline}
The constant difference term matches the lower endpoint since $H(0)=G(0)=0$. The numerator is $O(E-u)$ near $E$. The first term is positive for large $i$ by \eqref{K:surf:r6}, and \eqref{K:surf:r8} gives a nonnegative integrand on the terminal part. On $[0,2^{-1/\nu}E]$ the negative contribution is bounded in magnitude by $C_{d,b}\sigma M$. Indeed $H(u)$ is at most the corresponding unnormalized deficit of order one of $S_i$, which is $O_{d,b}(M u^\nu)$ there by \eqref{K:surf:r5} at one and Theorem~\ref{ht:comparison}, which gives $F_1(S_i,u)\le(1+6/u)F_1(S_i,1)$. Thus for some $0<\delta\le\epsilon/8$ depending only on $d,b,\epsilon$, including zero by \eqref{K:surf:r7},
\[
             \widehat F_\sigma(E)\ge(1-\epsilon/6)A_\sigma M E^{-1/2}
                                           \qquad(0\le\sigma\le\delta).
\]

For each $x=tN$ so obtained take the interval
\[
             [x(1-(1-\epsilon/2)q(x)),\ x(1-(1-3\epsilon/4)q(x))] .
\]
Its integers satisfy $j>R_0(S_i,P_x)$ and $j(1+(1-\epsilon)q(j))\le x$ for large $i$ by \eqref{K:surf:r7} and $q(j)/q(x)\to1$ uniformly. This proves \eqref{K:surf:r3}. For $j\le y\le x$ use monotonicity of the Riesz sums from $P_y$ to $P_x$ and $V_i$ in the normalization. At $0\le\sigma\le\delta$ the loss in volume units is at most
\[
 V(1-(y/x)^{1+\sigma/\nu})\le
           (1+\epsilon/8)(1-\epsilon/2)V q(x)
            \le(1-3\epsilon/8)V q(x).
\]
Since $A_\sigma\ge A$ by log convexity of gamma, this leaves at least $(5\epsilon/24)A_\sigma M E^{-1/2}$ with $E=P_x$, sufficient for \eqref{K:surf:r4} at $P_y$ since $P_y/P_x\to1$. For $\delta\le\sigma\le1$ use \eqref{K:surf:r6} uniformly. For discrete comparison through order one the gain in \eqref{K:surf:r4} dominates the error $P_y^\sigma$ since $M\to\infty$. Indeed the integral of the decreasing Weyl summand over positive real ranks exceeds its sum over positive integer ranks by at most its value at rank zero. Above order one use Theorem~\ref{ds:main} on $U_i$.

The intervals lie in $[N,bN]$ for large $i$ and have length $\epsilon x q(x)/4\ge\epsilon N q(bN)/4$. The left endpoint map in $x$ has derivative $1+o(1)$ uniformly since $q(x)$ is proportional to $x^{-1/d}$. The union has length at least $(\epsilon/1024-o(1))(b-1)N$ by the measure bound for $B$. The component lengths tend uniformly to infinity since $N q(bN)=L A M b^{-1/d}\to\infty$. Each contributes at least half its length in integers, proving \eqref{K:surf:r2}.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}